\documentclass[11pt,letterpaper,oneside]{article}
\newif\ifbrief \brieffalse
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,booktabs,array,enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{xurl}
\usepackage[unicode,colorlinks=true,linkcolor=MidnightBlue,citecolor=TealBlue,urlcolor=MidnightBlue,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\newcommand{\Byline}{ZiBo Diao\\[4pt]{\normalsize Tsinghua University}}
\newcommand{\PaperTitle}{The Tensor Spectrum of Stabilizer States and the Failure of Cancellation}

\ifbrief\else
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\fi
\AtBeginDocument{\theoremstyle{remark}}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\T}{\mathbb T}

\newcommand{\E}{\mathbb E}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\GL}{\operatorname{GL}}

\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\rad}{\operatorname{rad}}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\conv}{\operatorname{conv}}
\newcommand{\Var}{\operatorname{Var}}

\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\tv}{^{\mathsf T}}

\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\prj}[1]{\ket{#1}\!\bra{#1}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\wh}[1]{\widehat{#1}}
\newcommand{\ol}[1]{\overline{#1}}
\newcommand{\cliff}{\simeq_{\mathrm{PLC}}}
\newcommand{\plu}{\simeq_{\mathrm{PLU}}}
\newcommand{\nplu}{\not\simeq_{\mathrm{PLU}}}
\newcommand{\rest}{\succeq}
\newcommand{\code}{\mathsf C}
\newcommand{\CT}{\code_T}
\newcommand{\BT}{\overline T}
\newcommand{\Ps}{\Psi_q}
\newcommand{\Pn}{\mathsf P_n}
\newcommand{\Hn}{\mathsf H_n}
\newcommand{\Ring}{\mathcal G}

\newcommand{\Gauss}{\mathcal N}

\newcommand{\Price}{\mathcal P}
\newcommand{\FT}{\mathcal F}

\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\unit}{\mathbf 1}

\newcommand{\sect}[1]{Section~\ref{#1}}
\newcommand{\thm}[1]{Theorem~\ref{#1}}
\newcommand{\lem}[1]{Lemma~\ref{#1}}

\newcommand{\prop}[1]{Proposition~\ref{#1}}
\newcommand{\app}[1]{Appendix~\ref{#1}}
\newcommand{\tabref}[1]{Table~\ref{#1}}
\newcommand{\figref}[1]{Figure~\ref{#1}}

\allowdisplaybreaks[1]
\hypersetup{pdftitle={\PaperTitle},pdfauthor={ZiBo Diao (Tsinghua University)},pdfkeywords={tensor spectrum, stabilizer states, catalytic conversion, Clifford group}}
\setlist{itemsep=3pt,topsep=5pt}
\begin{document}
\pagenumbering{roman}
\thispagestyle{empty}
\pdfbookmark[1]{Title and abstract}{cover}
\begin{center}
\vspace*{0.36in}
{\LARGE\bfseries The Tensor Spectrum of Stabilizer States\\[5pt] and the Failure of Cancellation\par}
\vspace{1.1em}
{\large\Byline\par}
\vspace{1.25em}
{\large\bfseries Abstract\par}
\end{center}
A pure stabilizer state \(T\) determines a classical code consisting of its Pauli labels with the scalar phases erased. Write \(\CT\) for the uniform superposition over this code, with each party holding its own pair of labels. For at least two parties, we prove that every point \(F\) of Strassen's asymptotic spectrum of complex tensors satisfies
\[
 F(T)=F(\BT)=\sqrt{F(\CT)} .
\]
This holds for arbitrary finite abelian local groups. A fixed party-local Clifford circuit converts \(T\otimes\BT\) into \(\CT\) with one additional copy of \(T\) returned exactly. A second transformation implements complex conjugation on four identical copies. The circuit may depend on the state, and four is the smallest bound valid for all local groups.

The identities reduce evaluation on a single stabilizer state to evaluation on a subgroup code. Using the Gaussian cut theorem for abelian codes, we obtain a formula on every compatible ordinary Euclidean spectral system. It integrates the logarithm of the Schmidt rank over hyperplane cuts. The finite-copy identities and their consequences for the full tensor spectrum are independent of this geometric input.

The catalyst cannot in general be cancelled. For every odd \(n\geq5\), three copies of the \(n\)-qubit cycle graph state can be decomposed into either three or two indecomposable factors by party-local Clifford gates. This answers the qubit uniqueness question of Englbrecht, Kraft, and Kraus in the negative. Each factor remains indecomposable under arbitrary party-local unitaries, even when one permits arbitrary pure-state factors. We prove this by recovering orthogonal decompositions of a bicharacter from three-party marginals.

On five parties, we exhibit a sum of restrictions for which every cut test allows two terms, yet the exact minimum grows exponentially with the number of copies.
\ifbrief\else

We also classify uniform changes of copy couplings, exhibit states of even local order for which no positive power admits a subgroup-code representative, and give dimension-independent additive overheads for exact restrictions between \(T\) and its label code. We give an exact planar expression and a randomized relative approximation algorithm in arbitrary dimension for the Gaussian integral.
\fi\par
\clearpage
\pdfbookmark[1]{Contents}{contents}
\tableofcontents
\clearpage
\pagenumbering{arabic}
\section{Introduction}\label{sec:intro}

A simple obstacle arises when using tensor products to compare distributed quantum states. Suppose the same auxiliary state appears on both sides of an equivalence,
\[
 T\otimes X\simeq T\otimes Y .
\]
Every positive multiplicative invariant takes the same value on \(X\) and \(Y\). Does the equivalence itself survive cancellation? We give an example on five parties for which \(X,Y\) are qubit stabilizer states, the displayed equivalence uses only local Clifford gates, and even arbitrary local unitaries cannot take \(X\) to \(Y\). The factors in the two decompositions can be proved indecomposable even if one allows arbitrary pure states as factors.

The example comes from trying to evaluate stabilizer states in Strassen's asymptotic spectrum of tensors~\cite{Strassen}. Each point of this spectrum gives a numerical obstruction to obtaining one tensor from another by local linear maps. Such a point adds on direct sums and multiplies on tensor products. Flattening ranks provide simple examples. More elaborate points can be organized by placing the parties in Euclidean space and asking that a shared bit cost the distance between its two sites~\cite{Geometry}. A recent formula computes the resulting price for a uniform superposition over an abelian subgroup by integrating the logarithm of the Schmidt rank over hyperplane cuts~\cite[Theorem A.1]{Arithmetic}.

At first sight this formula is close to applying to stabilizers. A pure stabilizer state has a uniform magnitude on a coset of a subgroup~\cite{BvN}. The difficulty is its phase. Even the two-qubit vector
\[
 \tfrac12(\ket{00}+\ket{01}+\ket{10}-\ket{11})
\]
has matrix rank two, whereas replacing the minus sign by a plus gives rank one. On larger systems the support can be the entire computational basis and still reveal none of the cut structure. A reduction based on the support would erase exactly the information we hope to measure.

\subsection{A code that retains the phases}
Let party \(j\) have a register with orthonormal basis indexed by a finite abelian group \(G_j\), and set \(G=\prod_jG_j\). A Pauli operator translates by \(a\in G\) and multiplies the coefficient at \(h\) by a character \(\chi(h)\) and a scalar. For a pure stabilizer state \(T\), record the pairs \((a,\chi)\) of the Paulis fixing \(T\), forgetting their scalar phases. This gives a subgroup \(L_T\) of \(G\oplus\wh G\) of order \(|G|\). Let \(\CT\) be its uniform superposition. Party \(j\) keeps both \(a_j\) and \(\chi_j\). This code is generally much larger than the original support, but its alphabet has only twice the local logarithmic dimension.

\paragraph{Main result.}
For every ordinary spectral point \(F\) over \(\C\), on any fixed set of at least two parties, we obtain
\begin{equation}\label{eq:introidentity}
 F(T)^2=F(\CT),\qquad F(T)=F(\BT).
\end{equation}
Here \(\BT\) is coefficientwise complex conjugation in the specified bases. The identities hold for all pure Pauli stabilizer states, including composite local dimensions, noncomplemented support subgroups and even-order phases. They hold separately for each \(F\), before any optimization. In particular every cut rank of the code is the square of the corresponding cut rank of \(T\).

For a placement \(x=(x_j)\) in \(\R^d\), project the points onto a standard Gaussian vector \(g\). As a threshold \(t\) traverses the line, write \(A_{g,t}=\{j:\ip g{x_j}>t\}\). Let \(r_T(A)\) be the Schmidt rank of \(T\) across \(A\mid A^c\). Combining \eqref{eq:introidentity} with the code theorem of~\cite{Arithmetic} gives the formula
\begin{equation}\label{eq:introprice}
 H(T;x)=\frac{\sqrt{2\pi}}2\,
 \E_{g\sim\Gauss(0,I_d)}
 \int_{\R}\log_2 r_T(A_{g,t})\dd t .
\end{equation}
It applies to every compatible ordinary spectral system on the \emph{whole} Euclidean flat, allowing coincident positions. The system must assign prices coherently when sites are added, with a scaled logarithm of one ordinary point on each finite set. This requirement is stronger than selecting a spectral point on the given parties. Equation~\eqref{eq:introprice} uses the geometric results of~\cite{Geometry,Arithmetic}. The identities \eqref{eq:introidentity}, the factorization theorems and the exact restriction rates below are independent of them.

To see the normalization, two sites at distance one are separated by thresholds in a random interval of mean length \(\sqrt{2/\pi}\). For three sites with singleton ranks \(4,4,2\) the price becomes a weighted sum of distances, with weights \(3/2,1/2,1/2\) on \(12,13,23\). The example in \app{app:examples} attains these ranks, although its support without the phase has all three ranks two. The extra information is carried by \(L_T\).

\subsection{Two changes of variables}
A local operation may combine any registers belonging to one party. The notation \(\cliff\) specifies that those operations are Clifford, and \(X^m\) denotes \(m\) copies regrouped by party. We construct
\begin{equation}\label{eq:introcopies}
 T^2\otimes\BT\cliff T\otimes\CT,\qquad
 T^4\cliff\BT^{\,4},\qquad
 T^9\cliff T\otimes\CT^4 .
\end{equation}
The first circuit is fixed by the register groups. The second can depend on the state. Its uniform copy count is best possible even for unrestricted local unitaries.

Here is why a third register helps. After translation, the amplitudes on a subgroup \(D\) are proportional to a quadratic phase \(q\) with
\(q(a+b)=q(a)q(b)B(a,b)\),
where \(B\) is a symmetric bicharacter. The labels are precisely the pairs with \(a\in D\) and \(\chi|_D=B(a,\cdot)\). A Fourier transform on \(b\) extracts this relation from \(B(a,b)\). But in two copies of opposite sign the natural substitution gives \(q(a+b)/q(b)=q(a)B(a,b)\). The residual \(q(a)\) may itself encode entanglement.

Instead change three variables at once. The substitution with outputs \(a+c,b+c,a+b+c\) has determinant \(-1\), and
\[
 q(a+c)q(b+c)\overline{q(a+b+c)}=q(c)B(a,b)^{-1}.
\]
The residual phase is now entirely on the returned register \(c\). This works even on a shifted coset without knowing the shift. For the second transformation use a four-square matrix \(Q\) with \(Q\tv Q=-I\) modulo the group exponent. Its action conjugates the polarization. The amplitudes can still differ by a character. Extending that character to the full local product removes the mismatch. This is where the even-order issue is resolved. Applying any positive multiplicative spectral point to the first two identities now gives \eqref{eq:introidentity}. For the third identity set aside one register and process the remaining four conjugate pairs with it.

\subsection{Why one cannot cancel the register}
Write \(\Pn\) for the graph state of an odd cycle on \(n\geq5\) labelled parties, one qubit at each. Consider two layers. Connect neighbors within their layers to obtain \(\Pn^2\), or cross the layers on each edge to obtain \(\Hn\). A Hadamard on the second register of each party converts \(\Hn\) to \(\code_{\Pn}\). Since \(\Pn\) is real,
\[
 \Pn^3\cliff\Pn\otimes\Hn.
\]
The point is that \(\Hn\) is indecomposable. This gives decompositions of different lengths and answers the question of Englbrecht, Kraft and Kraus~\cite[p.~18]{EKK}. Testing graph connectivity or Schmidt ranks across partitions of parties would miss the central difficulty. Both factors of a putative decomposition could occupy all the parties, each in an unknown local basis.

We recover the factors from a family of locally observable operators. Label a cycle by a finite abelian group \(A\) with a perfect symmetric bicharacter \(b\), and multiply the edge weights \(b(x_i,x_{i+1})\). The marginal on three consecutive parties determines two full diagonal algebras at each site. The corresponding bases are the group basis and the Fourier basis of \(b\). A factorization must split both algebras as tensor products. Measuring the triple in the appropriate bases produces the relation \((x,x+z,z)\), so both factor labelings must come from cosets of complementary subgroups. Ratios of basis overlaps then show that these subgroups are orthogonal for \(b\). Finally a single Fourier vector separates the remaining local phases. This proves that \emph{every} decomposition under arbitrary party-local unitaries comes from an orthogonal decomposition of \(b\).

In the binary case the two indecomposable forms are a line of norm one and an alternating plane. Three orthogonal lines are isometric to a line plus such a plane. Two orthogonal lines cannot be isometric to the plane. The distinction persists on taking equal positive powers. We show that even sequences of restrictions cannot approximate one by the other at equal block length. Nevertheless their asymptotic restriction rates in both directions are one.

\subsection{Consequences for computation and conversion}
\paragraph{Uniform classification.}
A symmetric matrix \(M\) on copy indices specifies a quadratic phase by coupling copies through \(B\). For a fixed bound \(N\) divisible by the group exponents, we distinguish three tests, all uniform over the allowed states. Local unitary equivalence is controlled by congruence over \(\Z/N\Z\). Equality at every spectral point is controlled by separate invertible row and column operations. Local equivalence after some positive number of copies requires, in addition to row and column equivalence, matching alternation at each power-of-two layer. Four copies suffice whenever any number works. The necessity proofs test a pentagon with a cyclic group at each site, or a family of bipartite character matrices.

\paragraph{Exact restriction rates.}
For \(s\) parties put \(K(s)=(s-1)\lceil(s-1)/2\rceil\). In the model of arbitrary local linear maps, denoted by \(\rest\), we obtain
\[
 T^{2m+3}\rest\CT^m,\qquad
 \CT^{m+1+K(s)}\rest T^{2m}.
\]
The initial catalyst costs at most \(K(s)\) copies of the code, regardless of local dimension. We produce it by pairing random product contractions with a tree of minimum cuts. The two rates for a nonproduct state are therefore \(1/2\) and \(2\), and conversion between two such states has the same rate as conversion between their two label codes.

\paragraph{An exponential separation.}
A nonnegative average of log cut ranks cannot strengthen all individual cut comparisons for one stabilizer state against another. Sums are different. On five parties take the cycle state \(\Gamma_N\) with edge phases \(\exp(2\pi i xy/N)\) for \(x,y\in\Z/N\Z\), \(N\geq2\). Each summand may use four maximally entangled pairs along the path, with dimensions \(N^m,N^p,N^{2m-p},N^m\). It may choose its own \(p\in\{0,\ldots,2m\}\). The smallest number of such restrictions whose ordinary sum is \(\Gamma_N^m\) is \(N^m\), while two terms meet every individual rank test. For a related source built with direct sums the exact conversion rate is \((\log_2 N+1)/(2\log_2 N)\), strictly below the individual cut bound of one when \(N>2\). A direct proof with projections at the two ends of the path gives these conclusions without Euclidean inputs and determines the logarithmic finite-length correction.

\paragraph{Algorithms.}
Given stabilizer generators, a single cut rank is computable in polynomial bit time. In the plane the Gaussian integral is a sum over chords, with coefficients given by logarithms of subgroup indices. In any dimension a relative approximation uses \(O(\eps^{-2}\log(1/\delta))\) independent Gaussian vectors for accuracy \(\eps\) and failure probability \(\delta\). We also give a random-bit implementation.

\subsection{Related work}\label{sec:related}
The abelian normal form is due to Bermejo-Vega and Van den Nest~\cite{BvN}. For prime fields, a related construction converts stabilizer codes into Calderbank--Shor--Steane (CSS) codes. We compare with the map of Liu, Tantivasadakarn and Albert~\cite{LTA} and its subspace-code predecessor~\cite{KP}. In the pure case the doubled translation space is \(L\), and the character space contains \(\{(z,-x):(x,z)\in L\}\). Isotropy and the dimension count identify this space with the dot-product annihilator of \(L\). The present issue is to convert copies of the original \emph{state} into that representative, with the parties fixed and an explicit catalyst.

Spectral points have also been used to lower-bound the number of stabilizer states whose sum is a given vector~\cite{Ryan,LZ}. In particular, Liu and Zhou use a three-party stabilizer normal form to control the value of each summand. The manuscript~\cite{Raj} considers related bounds for prime-dimensional systems. Here we evaluate a stabilizer on an arbitrary number of parties, allowing different finite abelian alphabets. In our sum problem the target itself is a stabilizer and the allowed summands are restrictions of specified wire networks.

Orthogonal actions on tensor powers also occur in Clifford duality~\cite{GNW,MMG}. The present operations act within each party on copies of a specified state. In particular our four-copy statement permits a state-dependent correction. Recognition of CSS representatives under single-qubit Cliffords or unitaries is studied in~\cite{WK,Wang}. Here a party may mix all of its registers and the local alphabets may be arbitrary finite abelian groups.

Bravyi, Fattal and Gottesman studied extraction and decompositions of multipartite stabilizer states~\cite{BFG}. Englbrecht, Kraft and Kraus characterize party-local Clifford equivalence using simultaneous congruence of commutation matrices~\cite[Theorem 7]{EKK}. They prove uniqueness in odd prime dimension and under additional restrictions for qubits, ask the general qubit question in their conclusion, and already record the non-neutrality of the five-cycle in Appendix H. Non-neutrality alone does not provide two decompositions into indecomposable factors. The example here uses the binary identity \eqref{eq:binary} together with the classification under arbitrary local unitaries.
\ifbrief\else
We revisit the commutation matrices in \app{app:tuples}, where the two matrices of edge weights yield realizable tuples that are simultaneously left-right equivalent but not simultaneously congruent.

The Euclidean input is the shared-label law of~\cite{Geometry} and the abelian code formula in~\cite[Appendix A]{Arithmetic}. Both are used as preprint results. We give the reduction for stabilizers over \(\C\) and spell out a second dependency path in \app{app:code}. We make no assertion that the approximation or correlation theorems for other classes of tensors in those works extend to general stabilizer states.
\fi

\paragraph{Methodology.}
Codex was used to develop the algebraic constructions and proofs. Gemini and Claude critiqued the underlying draft. The arguments below can be checked directly. The final statement on AI methodology specifies the scope of this assistance.

\paragraph{Organization.}
Sections~\ref{sec:model}--\ref{sec:price} prove the spectral identity, and \sect{sec:ring} proves the failure of cancellation. We give the supporting algebra in \app{app:algebra}. Appendices~\ref{sec:obstruction}--\ref{sec:stable} treat code representatives and the uniform classification. For conversion rates, sums of restrictions and algorithms, see Appendices~\ref{sec:rates}--\ref{sec:computation}. The remaining appendices give the complex code argument, commutation matrices, examples and finite-bit analysis.
\section{From a state to its label code}\label{sec:model}

\subsection{Local operations and spectral points}
Fix a finite nonempty set \(J\) of labelled parties. A tensor is a vector in a tensor product of finite-dimensional complex vector spaces. A \emph{restriction} \(X\rest Y\) is an identity
\[
 Y=\Bigl(\bigotimes_{j\in J} A_j\Bigr)X
\]
for linear maps \(A_j\) between the respective local spaces. In all products we regroup registers by party, and write \(X^m=X^{\otimes m}\). The power \(X^0\) is the product of one-dimensional units. A direct sum uses two disjoint coordinate blocks at \emph{every} party. All logarithms are to base two unless indicated otherwise.

We write \(X\plu Y\) for equivalence by party-local unitaries, up to a global phase. When comparing different ambient spaces we take the local supports first. These are the images of the one-party reduced density operators, equivalently the column spaces of the one-party flattenings. The product of the support projections fixes the state. Thus this convention permits unused coordinates and local pure ancillas, and an equivalence gives restrictions in both directions. A shared auxiliary state will always be shown explicitly. The notation \(X\cliff Y\) refers to the indicated Pauli structures on the given registers, without identifying arbitrary support compressions with Clifford maps.

For \(|J|\geq2\), an \emph{ordinary spectral point} is a nonnegative real function \(F\) of tensors on \(J\), monotone under restriction, multiplicative under products and additive under direct sums, with \(F(0)=0\) and value one on nonzero product tensors~\cite{Strassen}. Any nonzero entry can be selected by local maps. Consequently \(F(X)\geq 1\) for \(X\ne 0\). Scalar multiples by nonzero numbers and local invertible changes of basis preserve \(F\). For \(A\subseteq J\), let \(r_T(A)\) be the matrix rank across \(A\mid A^c\) and set \(h_T(A)=\log r_T(A)\) for \(T\ne 0\). A nontrivial cut rank is itself a spectral point. Trivial cuts have rank one on nonzero tensors.

\subsection{Pauli operators over abelian groups}
Let \(G=\prod_{j\in J}G_j\) be a product of finite abelian groups. Its exponent \(E=\exp(G)\) is the least positive integer annihilating every element. Write group elements additively. Characters form \(\wh G=\Hom(G,\T)\), where \(\T\) is the unit circle. On \(\C[G]\) use the orthonormal group basis and put
\[
 X(a)\ket h=\ket{h+a},\qquad Z(\chi)\ket h=\chi(h)\ket h.
\]
Our Paulis are \(\lambda X(a)Z(\chi)\) with \(\lambda^{2E}=1\). This convention accommodates even \(E\). Indeed the \(E\)th power is \(\lambda^E\chi(a)^{E(E-1)/2}I\), so fixing a nonzero vector already forces \(\lambda^{2E}=1\). The labels and their commutators are
\begin{equation}\label{eq:comm}
\begin{aligned}
 V(G)&=G\oplus\wh G,\\
 \Omega((a,\chi),(b,\psi))&=\chi(b)\psi(a)^{-1}.
\end{aligned}
\end{equation}
A local Clifford maps projective Pauli lines bijectively to projective Pauli lines by conjugation. It therefore induces a group isomorphism preserving \(\Omega\). We allow Fourier transforms from a group to its dual. On qubits the lines criterion agrees with the usual Clifford condition, since squaring a Pauli gives \(\pm I\).

A \emph{pure stabilizer state} \(T\) is a unit vector spanning the fixed space of a Pauli subgroup \(\mathcal S\). Denote its group of labels by \(L_T\leq V(G)\). The code we use throughout is
\begin{equation}\label{eq:CT}
 \CT=|G|^{-1/2}\sum_{(a,\chi)\in L_T}\ket{a,\chi}.
\end{equation}
Each party holds \(a_j,\chi_j\). More generally, for a subgroup \(C\leq\prod_j A_j\), write
\(\ket C=|C|^{-1/2}\sum_{c\in C}\ket c\).
We call this a \emph{subgroup-code state}.

\begin{lemma}[Labels and cuts]\label{lem:cuts}
The label group is isotropic for \(\Omega\), is independent of the chosen stabilizers and has order \(|G|\). For \(G_A=\prod_{j\in A}G_j\), put \(L_A=L_T\cap V(G_A)\), using identity labels elsewhere. Then
\begin{equation}\label{eq:cuts}
 r_T(A)=\frac{|G_A|}{|L_A|}
       =\frac{|\pi_A L_T|}{|G_A|},
\end{equation}
where \(\pi_A\) keeps the indicated coordinates. Each nonzero eigenvalue of the reduced state on \(A\) is \(1/r_T(A)\).
\end{lemma}
\ifbrief
\begin{proof}
A commutator fixing \(T\) is the identity, and no nonidentity scalar fixes \(T\). Thus the label map is injective with isotropic image. The average of \(\mathcal S\) is the orthogonal projector onto \(\C T\). A Pauli of nonidentity label has trace zero, by absence of fixed points or character orthogonality. Taking traces gives \(1=|G|/|\mathcal S|\). This also precludes a larger group fixing the vector. Tracing out \(A^c\) gives
\[
 \rho_A=|G_A|^{-1}\sum_{\ell\in L_A}P_{\ell,A},
\]
with stabilizer phases retained. The sum is \(|L_A|\) times a projector. Taking its trace proves the first equality and the eigenvalue assertion. Since \( |\pi_A L_T|=|G|/|L_{A^c}|\), symmetry of Schmidt rank proves the second.
\end{proof}
\else
To see the count, average the stabilizers to obtain the rank-one projector onto \(T\). After tracing out \(A^c\) only the labels in \(L_A\) survive. The resulting operator is a multiple of a projector. We give the calculation in \app{app:trace}.
\fi

\subsection{Where the phases live}
We recall the abelian stabilizer normal form~\cite{BvN} and derive the description of \(L_T\) with our signs. For \(D\leq G\), every character of \(D\) extends to \(G\). To adjoin \(a\notin D\), take \(m=\ord(a+D)\) in \(G/D\), choose \(z^m=\eta(ma)\), and set \(\eta(h+ka)=\eta(h)z^k\). Two choices of \(k\) for the same element differ by a multiple of \(m\), proving consistency. Iteration proves extension. In particular the annihilator \(D^\perp\) has order \(|G|/|D|\) and \(D^{\perp\perp}=D\). Characters on \(G\) factor by party, including those obtained by extension.

\begin{lemma}[Quadratic form of a stabilizer state]\label{lem:normal}
There exist \(D\leq G\), \(s\in G\), \(\alpha\in\T\), and \(q:D\to\T\) with \(q(0)=1\) such that
\begin{equation}\label{eq:normal}
 T=\alpha X(s)\Ps,\qquad
 \Ps=|D|^{-1/2}\sum_{a\in D}q(a)\ket a .
\end{equation}
For a symmetric bicharacter \(B\) on \(D\),
\begin{align}
 q(a+b)&=q(a)q(b)B(a,b),\label{eq:polar}\\
 L_T&=\{(a,\chi):a\in D,\ \chi|_D=B(a,\cdot)\}.\label{eq:labels}
\end{align}
Conversely every such quadratic phase gives a pure stabilizer state.
\end{lemma}
\ifbrief
\begin{proof}
Let \(D\) be the projection of \(L_T\) onto \(G\). Its diagonal labels annihilate \(D\) by isotropy and have order \(|G|/|D|\), so they are exactly \(D^\perp\). Choosing any nonzero coefficient at \(s\), these labels force all other nonzero entries into \(s+D\). Translation labels act transitively there and preserve absolute values, giving \eqref{eq:normal}.

For each \(a\in D\) choose a lift \((a,\chi_a)\in L_T\). Translation of the state changes only Pauli scalars. In the centered state the fixing operator is \(q(a)X(a)Z(\chi_a)\), as seen from the coefficient at \(a\). The coefficient at \(a+b\) gives \eqref{eq:polar} with \(B(a,b)=\chi_a(b)\). Different lifts agree on \(D\). Closure of the labels gives multiplicativity in \(a\), and isotropy gives symmetry. All extensions occur.

Conversely the operators \(q(a)X(a)Z(\chi)\) with \eqref{eq:labels} form a group fixing \(\Ps\). Iterating \eqref{eq:polar} gives \(q(a)^E B(a,a)^{E(E-1)/2}=1\), so the phases are allowed. Extension counts \(|G|\) operators and the trace argument gives purity.
\end{proof}
\else
Here \(D\) is the translation projection of \(L_T\). Its annihilator consists of the diagonal labels, which force the support to lie in a single coset. A translation by \(a\) changes the phase by a constant times a character. Removing the constant leaves \(B(a,\cdot)\). See \app{app:quad} for both directions and \app{app:phase} for the contribution of \(B\) to cut ranks.
\fi
\section{A catalyst and a change of phase}\label{sec:normalization}
The label code records both the support \(D\) and the polarization \(B\). Define
\[
 \Phi_K=|D|^{-1}\sum_{a,b\in D}B(a,b)\ket{a,b},
 \qquad K=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
The Fourier transform
\(
 \FT_G\ket b=|G|^{-1/2}\sum_{\chi\in\wh G}\ol{\chi(b)}\ket\chi
\)
is party-local and exchanges the two kinds of Pauli lines. By character orthogonality,
\begin{equation}\label{eq:FT}
 (I\otimes\FT_G)\Phi_K=\CT .
\end{equation}
Indeed the sum over \(b\) vanishes unless \(\chi|_D=B(a,\cdot)\), in which case it is \(|D|\). Negating \(b\) first gives the same conversion for \(\ol{\Phi_K}\).

\subsection{An exact catalyst}
On a centered pair \(\Ps\otimes\ol{\Ps}\), the change of variables \((a+b,b)\) exposes the obstruction. The phase is \(q(a)B(a,b)\). Fourier transformation yields the right labels but leaves \(q(a)\) attached. A third register absorbs precisely that factor.

\begin{theorem}[A fixed three-register circuit]\label{thm:catalyst}
For every pure stabilizer state in the given group bases,
\begin{equation}\label{eq:cat}
 T^2\otimes\BT\cliff T\otimes\CT .
\end{equation}
For fixed local groups the same circuit works for all these states.
\end{theorem}
\begin{proof}
In the input sum make the substitution
\[
 (h_1,h_2,h_3)=(a+c,b+c,a+b+c).
\]
Its matrix has determinant \(-1\). The inverse is
\((h_3-h_2,h_3-h_1,h_1+h_2-h_3)\).
This is a basis permutation within each party and a Clifford, since a group automorphism \(U\) sends translation labels to \(Ua\) and characters to \(\chi\circ U^{-1}\).

The new support is \(D\times D\times(s+D)\). Writing \(v=c-s\), the phase, apart from \(\alpha^2\ol\alpha=\alpha\), is
\begin{equation}\label{eq:cancel}
 \frac{q(a+v)q(b+v)}{q(a+b+v)}
 =q(v)B(a,b)^{-1}.
\end{equation}
This follows by expanding \eqref{eq:polar}. The third register contains the input \(T\) with its original translation and phase. Negating \(b\) and applying \eqref{eq:FT} to the other two registers completes the conversion.
\end{proof}

\subsection{Congruence controls polarization}
Write \(R_N=\Z/N\Z\), where \(N\geq2\) is any multiple of \(E\). For an integral symmetric \(m\times m\) matrix \(M\), put
\begin{align}
 q_M(h)&=\prod_i q(h_i)^{M_{ii}}\prod_{i<j} B(h_i,h_j)^{M_{ij}},\label{eq:qM}\\
 \Phi_M(T)&=|D|^{-m/2}\sum_{h\in D^m}q_M(h)\ket h .\label{eq:phi}
\end{align}
We suppress \(T\) when clear. These are stabilizer states by \lem{lem:normal}, because
\begin{equation}\label{eq:polM}
 \frac{q_M(h+k)}{q_M(h)q_M(k)}
 =\prod_{i,j}B(h_i,k_j)^{M_{ij}} .
\end{equation}
Thus \(I_m,-I_m,K\) encode respectively copies, conjugate copies and the code up to local Clifford operations. Orthogonal direct sums of matrices give tensor products.

\begin{lemma}[Character correction]\label{lem:cong}
If \(U\in\GL_m(R_N)\) and \(U\tv M U=M'\) modulo \(N\), then \(\Phi_M\cliff\Phi_{M'}\).
\end{lemma}
\begin{proof}
Any lift of \(U\) gives an automorphism of \(G^m\) preserving \(D^m\), since \(N\) annihilates \(G\). The inverse basis permutation gives amplitude \(q_M(Uh)\). By \eqref{eq:polM} the quotient \(q_M(Uh)/q_{M'}(h)\) has trivial polarization, since all values of \(B\) are \(N\)th roots of unity. It is a character of \(D^m\). Extend to \(G^m\) and apply the inverse character at each party.
\end{proof}

The correction can be necessary. On \(D=G=\Z/4\Z\) take \(q(x)=\exp(2\pi i x^2/8)\). The matrices \([1]\) and \([5]\) coincide modulo four, yet \(q(x)^5/q(x)=(-1)^x\). Only the Clifford class is independent of the integral lift. Changing \(s\) to \(s+a\) for \(a\in D\) replaces \(q(h)\) by \(q(h)B(a,h)\), again changing \eqref{eq:qM} only by a character.

\begin{lemma}[Four squares over the residue ring]\label{lem:four}
For each \(u\in R_N^\times\) there is \(Q\in\GL_4(R_N)\) with \(Q\tv Q=u I_4\). For odd \(N\), two squares suffice and one may use a \(2\times2\) matrix.
\end{lemma}
\ifbrief
\begin{proof}
Modulo an odd prime \(p\), the set of squares and its translate under \(x\mapsto u-x\) each have size \((p+1)/2\). Hence \(a^2+b^2=u\) has a solution with a nonzero coordinate, say \(a\). Changing \(a\) by \(tp^k\) adjusts the next digit by \(2at\) modulo \(p\). This lifts to every prime power. The columns \((a,b)\), \((-b,a)\) are orthogonal of norm squared \(u\).

For powers of two, start modulo eight. The sums of squares of \((1,0,0,0)\), \((1,1,1,0)\), \((1,2,0,0)\) and \((1,1,1,2)\) represent \(1,3,5,7\) respectively. For \(k\geq3\), adding \(2^{k-1}\) to an odd coordinate toggles bit \(k\) of the sum of squares and preserves all lower bits. Combine the representations by the Chinese remainder theorem and take
\[
 Q=\begin{pmatrix}
 a&-b&-c&-d\\
 b&a&-d&c\\
 c&d&a&-b\\
 d&-c&b&a
 \end{pmatrix}.
\]
Column products give \(Q\tv Q=(a^2+b^2+c^2+d^2)I_4\). Hence \(u^{-1}Q\tv\) is an inverse.
\end{proof}
\else
One can represent \(u\) by four squares locally at each prime power and combine the representations by the Chinese remainder theorem. Multiplication by the resulting quaternion scales the standard form by \(u\). The lifting argument and the matrix appear in \app{app:four}.
\fi

\begin{theorem}[Four copies]\label{thm:conjugate}
Put \(T^{[u]}=\Psi_{q^u}\). If \(u\) is a unit modulo \(N\), then \(T^4\cliff(T^{[u]})^4\). In particular
\begin{equation}\label{eq:four}
 T^4\cliff\BT^{\,4}.
\end{equation}
\end{theorem}
\begin{proof}
Apply \lem{lem:cong} to \(M=I_4,\ M'=uI_4\) using \lem{lem:four}. For \(u=-1\) restore the translation and an overall phase.
\end{proof}

All operations are complex linear. The copy count is uniform, while the correction can depend on \(T\).
\ifbrief\else
In fact suppose a fixed unitary sends the \(m\)th power of each group basis vector and each Fourier basis vector to its complex conjugate up to phase. Compare the inner products of these two families. The trivial character and the zero group element first force all phases to agree. Then \(\chi(a)^{2m}=1\) for all \(a,\chi\), so \(E\mid 2m\). A bounded number of copies cannot work in this state-independent sense for unbounded exponents.
\fi

\begin{corollary}[Finite normalization]\label{cor:nine}
For every integer \(b\geq0\),
\begin{equation}\label{eq:nine}
 T^{8b+1}\cliff T\otimes\CT^{4b}.
\end{equation}
\end{corollary}
\begin{proof}
Change four of nine copies to their conjugates. Keep one \(T\) and use it four times in \eqref{eq:cat}. This proves the case \(b=1\), which iterates.
\end{proof}
\ifbrief\else
Conjugating \eqref{eq:cat} returns a copy of \(\BT\) instead, because \(\CT\) is real. For \(j=1,2,3\) this also gives \(T^{4+j}\cliff\CT^j\otimes\BT^{\,4-j}\), using a conjugate catalyst after changing the first four copies.
\fi
\section{Evaluation on the tensor spectrum}\label{sec:price}

\begin{theorem}[Pointwise identity]\label{thm:spectrum}
For any \(T\) as in \lem{lem:normal} on at least two labelled parties, every ordinary spectral point over \(\C\) satisfies
\begin{equation}\label{eq:spectrum}
 F(T)=F(\BT),\qquad F(T)^2=F(\CT).
\end{equation}
For every cut, including the trivial cuts,
\begin{equation}\label{eq:squarecut}
 r_{\CT}(A)=r_T(A)^2 .
\end{equation}
\end{theorem}
\begin{proof}
By \eqref{eq:four}, \(F(T)^4=F(\BT)^4\). The values are positive, so the fourth roots agree. Applying \(F\) to \eqref{eq:cat} gives
\[
 F(T)^2 F(\BT)=F(T) F(\CT).
\]
Cancel the positive number \(F(T)\). The cut identity follows in the same way from \eqref{eq:cat} alone, since conjugation preserves matrix rank.
\end{proof}
\ifbrief\else
Alternatively \prop{prop:phase} applied to the subgroup \(L_T\) gives
\[
 r_{\CT}(A)=\frac{|\pi_A L_T|\,|\pi_{A^c}L_T|}{|G|}
 =\frac{|G_A|}{|L_A|}\frac{|G_{A^c}|}{|L_{A^c}|}.
\]
This verifies the square by direct counting.

The same argument as for conjugation applies to any field automorphism \(\sigma\) of \(\C\). It acts on the \(2E\)th roots of unity by a unit power \(u\). All relative phases in \eqref{eq:normal} belong to this group, so \(\sigma T\) differs from \(X(s)\Psi_{q^u}\) by a nonzero scalar. With \(N=2E\), \thm{thm:conjugate} gives \(F(\sigma T)=F(T)\) and \(T^4\cliff(\sigma T/\norm{\sigma T})^4\). The normalization matters because a general automorphism need not preserve the modulus of a global scalar.
\fi

\subsection{What is required of a Euclidean system?}
Place index \(j\) at \(x_j\in\R^d\). Group coincident indices, and allow a one-dimensional register at an unused site. An ordinary compatible system on the whole flat assigns \(H(X;x)\) to all finite placements. On each finite set \(S\) of positive diameter a single scale \(a_S>0\) and spectral point \(F_S\) give \(H=a_S\log F_S\) for all tensors on \(S\). Enlarging \(S\) preserves \(H\), and a shared bit between two sites has price their distance. A nonzero tensor on one site has price zero. We set \(H(0;x)=-\infty\). A shared \(r\)-valued label on \(I\) means the tensor
\[
 D_I(r)=\sum_{a=1}^r\bigotimes_{i\in I}\ket a_i
\]
with unit factors elsewhere. We call the two-site case a wire.

We use two results from the Euclidean spectral literature. The first concerns existence of these systems and the price of shared labels~\cite[Theorems 1.1, 1.2 and 5.3]{Geometry}. With \(g\sim\Gauss(0,I_d)\),
\begin{align}
 W(I)&=\sqrt{2\pi}\,\E_g\max_{z\in I}\ip gz,\label{eq:width}\\
 H(D_I(r))&= W(I)\log r.\label{eq:shared}
\end{align}
In particular \(a_S=W(S)\), since \(F_S(D_S(2))=2\). The prices are compatible across sets. The unscaled points need not be.

The second input is the Gaussian cut formula for finite abelian subgroup codes~\cite[Theorem A.1, p.~92]{Arithmetic}. For \(A_{g,t}=\{j:\ip g{x_j}>t\}\), define
\begin{equation}\label{eq:gauss}
 \mathcal I_x(h)=\frac{\sqrt{2\pi}}2\,
 \E_g\int_{\R} h(A_{g,t})\dd t .
\end{equation}
The input asserts \(H(\ket C;x)=\mathcal I_x(h_{\ket C})\) for each such subgroup \(C\), over \(\C\) in our application.
\ifbrief\else
For clarity, \app{app:code} supplies the complex case from joint convexity and the shared-label law, following the method of that appendix.
\fi

\begin{theorem}[Gaussian cut formula for one state]\label{thm:gaussian}
Under the subgroup-code theorem just stated, every ordinary compatible system on the whole of \(\R^d\) and every placement, including repeated sites, satisfy
\begin{equation}\label{eq:main}
 H(T;x)=\tfrac12 H(\CT;x)=\mathcal I_x(h_T)
\end{equation}
for every pure finite abelian stabilizer state \(T\).
\end{theorem}
\begin{proof}
The local transformations in \sect{sec:normalization} act before merging equal sites, so they still work after merging. For positive diameter use \eqref{eq:spectrum} at the grouped point \(F_S\). The label set \(L_T\) is a subgroup of \(\prod_j(G_j\oplus\wh G_j)\), and all its amplitudes in \(\CT\) agree. The code theorem applies. Equation~\eqref{eq:squarecut} doubles the integrand, cancelling the factor \(1/2\).

The integrand is zero outside the projected range and at most \(\log|G|\). This range has finite expectation. Equal projections enter the cut together, and their finitely many endpoints have zero measure. When all sites coincide, including the case \(d=0\), both sides vanish.
\end{proof}

At distance \(s\) two sites are separated over an interval of expected length \(s\sqrt{2/\pi}\). Thus \eqref{eq:main} gives exactly \(s\log r\) for a matrix of rank \(r\). Also \(h_T(A)\) is the von Neumann entropy in bits by \lem{lem:cuts}. Neither a supremum over points nor a conjugation-invariance assumption enters the proof.

\ifbrief\else
The quadratic-phase hypothesis matters. \prop{prop:sign} in \app{sec:signs} exhibits a full-support sign tensor whose three singleton ranks are 16. Its price on a unit equilateral triangle is strictly below the cut integral.
\fi
\section{Cancellation fails on an odd cycle}\label{sec:ring}
A party may hold several registers. A decomposition amounts to choosing a tensor factorization of the registers at each party so that the joint pure state splits as a product of pure states after the allowed local transformations. A factor may have dimension one at some parties. We work on effective local supports, discard trivial factors, and count types up to reordering and the indicated local equivalences. In particular the factors may each involve \emph{all} parties. A Clifford decomposition of qubits splits the qubit registers within each party. A unitary decomposition allows arbitrary local Hilbert space factorizations.

\subsection{Two ways to double the cycle}
Let \(n\geq5\) be odd, \(A\) a finite abelian group of order \(q\), and \(b\) a perfect symmetric bicharacter on \(A\). Perfect means that \(t\mapsto b(t,\cdot)\) identifies \(A\) with \(\wh A\). Read indices modulo \(n\) and define
\begin{equation}\label{eq:ring}
 \Ring_n(A,b)=q^{-n/2}\sum_{x\in A^n}
 \Bigl(\prod_i b(x_i,x_{i+1})\Bigr)\ket{x}.
\end{equation}
Its polarization at \(x,y\) is \(\prod_i b(x_{i-1}+x_{i+1},y_i)\). It is a stabilizer state with label equations \(z_i=x_{i-1}+x_{i+1}\) in the character coordinates given by \(b\).

For \(A=\F_2^m\) and \(b(x,y)=(-1)^{x\tv By}\) with \(B\) symmetric invertible, write \(\Ring_n[B]\). In standard dot-product coordinates the labels now obey \(z_i=B(x_{i-1}+x_{i+1})\). Set
\[
 \Pn=\Ring_n[I_1],\qquad \Hn=\Ring_n[K].
\]
The former is the cycle graph state. The latter couples the two layers crosswise between neighboring parties (\figref{fig:ring}). The graph of \(\Hn\) is a single \(2n\)-cycle, still on \(n\) parties. Writing its two registers as \(a_i,c_i\), the sign exponent is \(\sum_i c_i(a_{i-1}+a_{i+1})\). Hence a Hadamard on each second register maps \(\Hn\) to \(\code_{\Pn}\).

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  edgea/.style={draw=black!84,line width=0.65pt},
  edgeb/.style={draw=teal!76!black,line width=0.8pt},
  party/.style={fill=black!4,draw=black!35,rounded corners=2pt,line width=0.38pt},
  dot/.style={circle,inner sep=1.8pt,draw=white,line width=0.4pt,fill=black}]
\foreach \x/\z/\name in {0/A/{\mathsf P_5^{2}},4.04/B/{\mathsf H_5}}{
  \begin{scope}[xshift=\x cm]
  \foreach \i in {0,...,4}{
    \pgfmathsetmacro{\ang}{90-72*\i}
    \pgfmathtruncatemacro{\j}{\i+1}
    \coordinate (\z o\i) at (\ang:1.37);
    \coordinate (\z i\i) at (\ang:0.91);
    \node[font=\footnotesize] at (\ang:1.72) {\j};
    \begin{scope}[rotate=\ang]
    \draw[party] (0.77,-0.14) rectangle (1.51,0.14);
    \end{scope}
  }
  \node at (0,0) {\(\name\)};
  \end{scope}
}
\foreach \i in {0,...,4}{
  \pgfmathtruncatemacro{\j}{mod(\i+1,5)}
  \draw[edgea] (Ao\i)--(Ao\j);
  \draw[edgeb] (Ai\i)--(Ai\j);
  \draw[edgea] (Bo\i)--(Bi\j);
  \draw[edgeb,preaction={draw=white,line width=2.1pt}] (Bi\i)--(Bo\j);
}
\foreach \z in {A,B}{
 \foreach \i in {0,...,4}{
  \node[dot] at (\z o\i) {};
  \node[dot,fill=teal!76!black] at (\z i\i) {};
 }
}
\end{tikzpicture}
\caption{The same five parties, two qubits each. Each shaded pair is one party. Parallel edges give two disjoint pentagons. Crossed edges give one ten-cycle. A crossing carries no vertex. Adding one ordinary pentagon makes the two states Clifford equivalent.}
\label{fig:ring}
\ifbrief\Description{Five labelled pairs of vertices are arranged on each of two pentagons. The left graph joins like layers. The right graph joins opposite layers and forms one cycle of length ten.}\fi
\end{figure}

Orthogonal sums of forms give products of cycle states. Over \(\F_2\),
\begin{equation}\label{eq:binary}
 M=\begin{pmatrix}1&1&0\\1&1&1\\1&0&1\end{pmatrix},
 \qquad M\tv M=[1]\oplus K .
\end{equation}
Thus the basis change \(\ket x\mapsto\ket{M^{-1}x}\) at each party gives
\begin{equation}\label{eq:twodecomp}
 \Pn^3\cliff\Pn\otimes\Hn .
\end{equation}
This identity also follows from \thm{thm:catalyst} since \(\Pn\) is real. Its significance depends on whether \(\Hn\) can split further. Graph connectivity alone would only test partitions of the vertices. We must also exclude changes of the local tensor factors.

\subsection{Three-party marginals determine the factors}
Define \(\ket{\wh t}_b=q^{-1/2}\sum_{y\in A} b(t,y)\ket y\). Call the computational and these Fourier bases \(Z\) and \(X\), respectively.
\begin{lemma}[Three consecutive parties]\label{lem:triple}
Writing \(P_x=\prj x\) and \(\wh P_t=\ket{\wh t}_b\bra{\wh t}_b\), the marginal at \(i-1,i,i+1\) is
\begin{equation}\label{eq:triple}
 \rho_{i-1,i,i+1}
   =q^{-2}\sum_{x,z\in A} P_x\otimes\wh P_{x+z}\otimes P_z .
\end{equation}
Each one-party marginal is \(I/q\).
\end{lemma}
\begin{proof}
Trace out the other parties in \eqref{eq:ring}. All edges entirely outside the triple cancel. Since \(i-2\) and \(i+2\) are distinct, summing their labels independently enforces equality of the two endpoint labels in the row and column by character orthogonality. Conditional on \(x,z\), the center has phase \(b(x+z,y)\) at \(y\). Normalization gives \eqref{eq:triple}.
\end{proof}

For a multipartite operator the \emph{contraction space} at one party is the span of the operators left by applying linear functionals at all other parties. In \eqref{eq:triple} these are precisely the full diagonal algebras of the \(Z,X,Z\) bases. Each projector can be selected by fixing two labels. Every party occurs in both roles.

\begin{theorem}[Factorization of an odd cycle]\label{thm:ring}
Suppose arbitrary unitary isomorphisms \(D_i:\C[A]\to\mathcal U_i\otimes\mathcal W_i\) turn \(\Ring_n(A,b)\) into \(\alpha\otimes\beta\) for pure states \(\alpha,\beta\). Then
\[
 A=U\oplus W,\qquad b(U,W)=1
\]
for subgroups with perfect restricted pairings. At every party the two local dimensions are \(|U|,|W|\) and
\[
 \alpha\plu\Ring_n(U,b|_{U\times U}),\qquad
 \beta\plu\Ring_n(W,b|_{W\times W}).
\]
Conversely, every such orthogonal decomposition gives a factorization. These assertions iterate for any number of factors.
\end{theorem}
\begin{proof}
\emph{The two bases split.}
A product state's three-party marginal is the product of the corresponding marginals of its factors. Its contraction space at party \(i\) is \(C\otimes D\), where \(C,D\) are their respective contraction spaces, since product functionals span the dual. This space is a unitary image of the diagonal algebra of dimension \(q\). Partial traces of its identity show that \(I_{\mathcal U_i}\in C\) and \(I_{\mathcal W_i}\in D\). Taking products and adjoints of \(c\otimes I\) and tracing out the second factor shows that \(C\) is a commutative unital star algebra. The same holds for \(D\).

Simultaneous unitary diagonalization bounds their dimensions by \(\dim\mathcal U_i,\dim\mathcal W_i\), respectively. Both bounds are attained since their product is \(q\). Consequently the minimal projections are exactly the projectors of a full product basis. This applies to the \(Z\) and \(X\) algebras independently. The factor algebras are fixed by partial traces, so the choices agree across triples with the same role. In particular this step does not assume a Pauli structure on either output.

\emph{The fibers are cosets.}
Write the resulting label bijections for \(Z,X\) as
\[
 x\mapsto(a_i(x),a'_i(x)),\qquad
 t\mapsto(c_i(t),c'_i(t)).
\]
Initially these target labels are just sets. The support of the measurement in \eqref{eq:triple} consists of triples \((x,x+z,z)\) in which any two entries determine the third and every pair occurs. On the output this support is a Cartesian product. Each factor inherits both properties. For uniqueness, pair two conflicting triples in one factor with the same triple in the other. Existence follows by projection. Thus
\begin{equation}\label{eq:fibers}
\begin{aligned}
 a_{i-1}(x)=a_{i-1}(x')\quad\Longleftrightarrow\quad
 c_i(x+z)=c_i(x'+z)
\end{aligned}
\end{equation}
for every \(x,x',z\). Use the two endpoints in one direction and the center and right endpoint in the other.

Taking \(z=0\) identifies the fiber relations of \(a_{i-1}\) and \(c_i\). Arbitrary \(z\) shows translation invariance. The class of zero is then a subgroup \(W\), and the classes are its cosets. Interchanging the endpoints identifies the fibers of \(a_{i+1}\) as well. Steps of length two traverse an odd cycle. Hence a single \(W\) works for all unprimed labels. Similarly a single \(U\) works for all primed labels. Bijectivity forces \(U\cap W=0\) and \(|A/W|\,|A/U|=|A|\), so \(A=U\oplus W\). This gives the local dimensions.

\emph{The two summands are orthogonal.}
For \(u\in U,w\in W\), adding \(u\) to a \(Z\) label changes only the first component. Adding \(w\) to an \(X\) label changes only the second. Write \(f(x,t)=\langle x\mid\wh t\rangle_b=q^{-1/2}b(t,x)\). All entries are nonzero. The product bases make the following cross ratio one, because both component overlaps and individual vector phases cancel. We obtain
\begin{equation}\label{eq:cross}
 1=\frac{f(x,t)f(x+u,t+w)}{f(x+u,t)f(x,t+w)}=b(w,u).
\end{equation}
A radical element of either restricted pairing is therefore in the radical on all of \(A\), so both restrictions are perfect.

\emph{The factors themselves are determined.}
Identify the two output \(Z\) bases using \(U,W\). Up to separate basis changes,
\[
 D_i\ket{u+w}=\lambda_i(u,w)\ket u\otimes\ket w.
\]
The Fourier vector \(\ket{\wh 0}_b\) maps to a product vector. Thus the matrix \((\lambda_i(u,w))\) has rank one. Since each entry has modulus one,
\[
 \lambda_i(u,w)=\lambda_i(u,0)\lambda_i(0,w)/\lambda_i(0,0).
\]
Absorb these phases into separate unitaries. Now \(D_i\) is the natural splitting followed by a product of unitaries. Orthogonality splits each edge weight in \eqref{eq:ring}, giving the asserted factors and the converse. Separating the first factor from the rest and iterating proves the last claim.
\end{proof}

For binary groups the natural splitting in linear bases is Clifford. If \(D_i\) is Clifford, then so is the residual product. Conjugating Paulis supported on just one factor shows that each of its two unitaries is Clifford. Thus the classification also applies to binary Clifford factorizations with their finer equivalence relation.

\ifbrief\else
\paragraph{The fifteen-qubit counterexample.}
Take \(n=5\). The group for \(\mathsf P_5\) has order two and admits no nontrivial splitting. For \(\mathsf H_5\) the group is \(\F_2^2\), and any proper nonzero subgroup is a line spanned by some \(v\). Since \(v\tv K v=0\), the pairing on that line is trivial. Thus \thm{thm:ring} rules out a splitting of either state. In \eqref{eq:twodecomp}, five parties holding three qubits each therefore have two decompositions of lengths three and two. Cancelling \(\mathsf P_5\) would identify the decomposable \(\mathsf P_5^2\) with the indecomposable \(\mathsf H_5\). This answers the question in~\cite[p.~18]{EKK}.
\fi

\begin{proposition}[Isometry criterion]\label{prop:isometry}
For the same odd \(n\geq5\), two states of the form \eqref{eq:ring} are party-locally unitarily equivalent exactly when their paired groups are isometric.
\end{proposition}
\begin{proof}
A local equivalence carries both diagonal algebras to their counterparts, hence induces label bijections \(\pi_i,\tau_i\) on the two bases. Formula~\eqref{eq:triple} gives
\[
 \tau_i(x+z)=\pi_{i-1}(x)+\pi_{i+1}(z).
\]
Subtract the three values at zero. Setting each argument in turn to zero identifies the two centered endpoint maps with the centered middle map. Oddness again gives one common map \(P\), and the displayed relation makes it additive. The overlap ratio in \eqref{eq:cross} on labels \(0,u\) and \(0,v\) gives \(b(v,u)=b'(Pv,Pu)\). Conversely the same isometry at every party is a Clifford basis change.
\end{proof}

\subsection{All binary factorization types}
\begin{corollary}\label{cor:binary}
Both \(\Pn\) and \(\Hn\) are indecomposable even under arbitrary party-local unitaries and arbitrary pure factors. The complete list of indecomposable decompositions of \(\Pn^m\) for \(m\geq1\), for either model, is
\begin{equation}\label{eq:decomps}
 \Pn^{m-2j}\otimes\Hn^j,\quad
 0\leq j\leq\lfloor(m-1)/2\rfloor .
\end{equation}
Every \(\Hn^r\) has just the decomposition into \(r\) copies of \(\Hn\).
\end{corollary}
\begin{proof}
A binary perfect symmetric form with a vector of norm one splits off a line \([1]\). Repeat until the complement is alternating. In a nonzero perfect alternating space any nonzero vector and a vector pairing to one with it split off \(K\). Thus the only indecomposable forms are \([1]\) and \(K\), since every line in \(K\) is degenerate. Equation~\eqref{eq:binary} replaces a line and a plane by three lines. A nonalternating form must retain at least one line, and all such multiplicities occur. An alternating form can contain none. Apply \thm{thm:ring} and \prop{prop:isometry}.
\end{proof}

\ifbrief
For \(m=3\), \eqref{eq:twodecomp} has lengths three and two. This answers the question in~\cite[p.~18]{EKK}. Already \(n=5\) uses just fifteen qubits at five parties.
\else
The obstruction to cancellation persists under tensor powers. The two binary forms \(I_{2r}\) and \(K^{\oplus r}\) have the same dimension but only the second is alternating. Adding one norm-one line makes them isometric.
\fi
For every \(r\geq1\),
\begin{align}
 \Pn^{2r}&\nplu\Hn^r,\label{eq:noncancel}\\
 \Pn^{2r+1}&\cliff\Pn\otimes\Hn^r.\label{eq:rcancel}
\end{align}
Yet every point has \(F(\Hn)=F(\Pn)^2\). On an even cycle one can swap the layers on one color class and turn every crossed edge into a parallel one. Oddness is essential.
\section{Discussion and open directions}\label{sec:discussion}

\paragraph{How expensive is the returned register?}
The odd cycle shows that a shared factor can change the answer to an exact local equivalence question. Its cost becomes negligible when the goal is to produce many copies by local linear maps. For example, \(\mathsf P_5^2\) and \(\mathsf H_5\) remain inequivalent at every equal positive block length, yet the optimal exact restriction rate in either direction is one. In general, \thm{thm:overhead} uses at most \(K(s)\) copies of \(\CT\) to prepare a first copy of \(T\). The subsequent computation can reuse it. Can the quadratic dependence on the number \(s\) of parties be improved? The proof allocates disjoint sets of copies to the edges of a cut tree.

\paragraph{What information do cut tests lose?}
For one stabilizer against another, integrating a valid pointwise comparison of log ranks preserves the comparison. For a sum of restrictions, one can instead ask which obstruction each summand meets. In the five-party path example, group the end parties into \(A=\{1,2\}\) and \(C=\{4,5\}\). Each end of the target \(\Gamma_N^m\) is maximally mixed on \(N^{2m}\) dimensions. Assign each summand to the end on which it has smaller rank, at most \(N^m\). Projecting away the assigned supports at both ends annihilates the sum. The two projections act on different registers, so the sum of the dimensions removed must be at least \(N^{2m}\). This proves the lower bound of \(N^m\) summands. \app{sec:apps} gives the matching construction and the direct-sum rate. The related problem for the five maximum matchings of a regular pentagon remains open between the bounds in \eqref{eq:planar}.

\paragraph{When do small marginals determine all factors?}
Triples recover both local bases and their pairing on odd cycles. On even cycles, steps of length two leave two separate classes of parties. The four-party case already needs a different argument. For which other graphs do marginals of bounded size determine every pure-state factorization?
\clearpage
\appendix
\addtocontents{toc}{\protect\par\protect\addvspace{.65em}\noindent\protect\textbf{Appendices}\protect\par}
\noindent{\large\bfseries Appendices\par}
\section{Algebraic details and a limit of the cut formula}\label{app:algebra}

\subsection{Counting labels and tracing out parties}\label{app:trace}
We prove \lem{lem:cuts}, including the assertion about the spectrum of the reduced state.
\begin{proof}
A commutator fixing \(T\) is the identity, and no nonidentity scalar fixes \(T\). Thus the label map is injective with isotropic image. The average of \(\mathcal S\) is the orthogonal projector onto \(\C T\). A Pauli of nonidentity label has trace zero, by absence of fixed points or character orthogonality. Taking traces gives \(1=|G|/|\mathcal S|\). This also precludes a larger group fixing the vector. Tracing out \(A^c\) gives
\[
 \rho_A=|G_A|^{-1}\sum_{\ell\in L_A}P_{\ell,A},
\]
with stabilizer phases retained. The sum is \(|L_A|\) times a projector. Taking its trace proves the first equality and the eigenvalue assertion. Since \( |\pi_A L_T|=|G|/|L_{A^c}|\), symmetry of Schmidt rank proves the second.
\end{proof}

\subsection{Recovering the quadratic phase from the labels}\label{app:quad}
We prove \lem{lem:normal} using the Pauli convention in \sect{sec:model}.
\begin{proof}
Let \(D\) be the projection of \(L_T\) onto \(G\). Its diagonal labels annihilate \(D\) by isotropy and have order \(|G|/|D|\), so they are exactly \(D^\perp\). Choosing any nonzero coefficient at \(s\), these labels force all other nonzero entries into \(s+D\). Translation labels act transitively there and preserve absolute values, giving \eqref{eq:normal}.

For each \(a\in D\) choose a lift \((a,\chi_a)\in L_T\). Translation of the state changes only Pauli scalars. In the centered state the fixing operator is \(q(a)X(a)Z(\chi_a)\), as seen from the coefficient at \(a\). The coefficient at \(a+b\) gives \eqref{eq:polar} with \(B(a,b)=\chi_a(b)\). Different lifts agree on \(D\). Closure of the labels gives multiplicativity in \(a\), and isotropy gives symmetry. All extensions occur.

Conversely the operators \(q(a)X(a)Z(\chi)\) with \eqref{eq:labels} form a group fixing \(\Ps\). Iterating \eqref{eq:polar} gives \(q(a)^E B(a,a)^{E(E-1)/2}=1\), so the phases are allowed. Extension counts \(|G|\) operators and the trace argument gives purity.
\end{proof}

\subsection{The contribution of the phase to cut ranks}\label{app:phase}
A pure CSS state has stabilizers generated by pure translations and pure character operators, possibly with scalar phases. Its label group is \(D\oplus D^\perp\), by isotropy and order. Hence \(B=1\) and \(q\) is a character. Extension and translation show that the state is a local Pauli image of \(\ket D\). Conversely \(\ket D\) is stabilized by the translations in \(D\) and the characters in \(D^\perp\). This identifies the CSS and subgroup-code questions under local equivalence.

\begin{proposition}[Phase contribution]\label{prop:phase}
Let \(D_1=D\cap G_A,\ D_2=D\cap G_{A^c}\) and let
\(\beta_A:D_1\to\wh{D_2}\) send \(a\) to \(B(a,\cdot)|_{D_2}\). Then
\begin{equation}\label{eq:phaserank}
 r_T(A)=\frac{|D|}{|D_1||D_2|}\,|\im\beta_A|.
\end{equation}
In particular \(r_{\ket C}(A)=|\pi_A C|\,|\pi_{A^c}C|/|C|\).
\end{proposition}
\begin{proof}
Remove translation and the normalization. The cosets of \(D_1\oplus D_2\) in \(D\) occupy mutually disjoint row and column sets. Indeed a shared row would give two representatives differing in \(D_2\), and similarly for columns. In the block at \(z\), the entry \(q(z+a+b)\) equals \(B(a,b)\) times invertible row and column multipliers, by \eqref{eq:polar}. Distinct character rows on \(D_2\) are orthogonal. Thus each block contributes precisely \(|\im\beta_A|\) to rank. The last assertion takes \(q=1\) and counts the kernels of the two projections.
\end{proof}

The first factor of \eqref{eq:phaserank} counts the support contribution. For full support this factor is one, even when the state has large Schmidt rank. This is why the label code in \eqref{eq:CT} is essential.

\subsection{Four squares and a change of copies}\label{app:four}
We prove \lem{lem:four}. The construction only requires the modulus \(N\) and \(u\in R_N^\times\).
\begin{proof}
Modulo an odd prime \(p\), the set of squares and its translate under \(x\mapsto u-x\) each have size \((p+1)/2\). Hence \(a^2+b^2=u\) has a solution with a nonzero coordinate, say \(a\). Changing \(a\) by \(tp^k\) adjusts the next digit by \(2at\) modulo \(p\). This lifts to every prime power. The columns \((a,b)\), \((-b,a)\) are orthogonal of norm squared \(u\).

For powers of two, start modulo eight. The sums of squares of \((1,0,0,0)\), \((1,1,1,0)\), \((1,2,0,0)\) and \((1,1,1,2)\) represent \(1,3,5,7\) respectively. For \(k\geq3\), adding \(2^{k-1}\) to an odd coordinate toggles bit \(k\) of the sum of squares and preserves all lower bits. Combine the representations by the Chinese remainder theorem and take
\[
 Q=\begin{pmatrix}
 a&-b&-c&-d\\
 b&a&-d&c\\
 c&d&a&-b\\
 d&-c&b&a
 \end{pmatrix}.
\]
Column products give \(Q\tv Q=(a^2+b^2+c^2+d^2)I_4\). Hence \(u^{-1}Q\tv\) is an inverse.
\end{proof}

\subsection{A sign tensor for which the cut formula fails}\label{sec:signs}
The common magnitude of the amplitudes and their finite phase order alone cannot imply \eqref{eq:main}. Give party \(i\in\{1,2,3\}\) a basis \(e^{(i)}_{j,a}\) for \(j\ne i\), \(1\leq a\leq8\). Let \(v_i\) be the all-ones vector. With registers in party order and \(k\) the remaining party, set
\begin{equation}\label{eq:sign}
 U=v_1\otimes v_2\otimes v_3
 -2\sum_{1\leq i<j\leq3}\Bigl(\sum_{a=1}^8
 e^{(i)}_{j,a}\otimes e^{(j)}_{i,a}\Bigr)\otimes v_k .
\end{equation}
No entry meets two different pairing conditions, since the common party would have to name two distinct partners. Thus \(U\) is a sign tensor supported on the full group \((\Z/16\Z)^3\).

\begin{proposition}\label{prop:sign}
All its nontrivial cut ranks are \(16\), yet on an equilateral unit triangle \(H(U;x)\leq(3/2)\log 13<\mathcal I_x(h_U)=6\).
\end{proposition}
\begin{proof}
Write \(M=\sum_a e^{(2)}_{3,a}\otimes e^{(3)}_{2,a}\) and \(B_0=v_2\otimes v_3-2M\). Since \(\rank M=8\), we have \(\rank B_0\geq7\). Rows of the first flattening are \(B_0-2e^{(2)}_{1,a}\otimes v_3\) and \(B_0-2v_2\otimes e^{(3)}_{1,a}\). A dependence with coefficient sum \(t\) gives
\(t B_0=2(u\otimes v_3+v_2\otimes w)\).
The right side has rank at most two, forcing \(t=0\). The vectors \(u,w\) each use only half the basis and hence must vanish. The row coefficients are all zero. Symmetry treats the other two cuts.

The normalized mean width of the triangle is \(3/2\) (also obtained by integrating the projected range). An ordinary sum is a restriction of a direct sum, by adding the two blocks at each party. Formula~\eqref{eq:sign} therefore gives \(F_S(U)\leq1+3\cdot 8^{2/3}=13\) by the wire law. All nontrivial threshold ranks are \(16\), giving the stated integral. Independently, two distinct rows in the first family disagree at \(32\) of their \(256\) signs. Their inner product is \(192\), so full local rank is incompatible with a flat marginal. This excludes a stabilizer representation by \lem{lem:cuts}.
\end{proof}
\section{When can one dispense with a catalyst?}\label{sec:obstruction}
We now ask a stronger question than whether two particular cycle states are equivalent. Can a cycle have \emph{any} subgroup-code representative, even on different local alphabets? Write \(\Gamma(A,b)=\Ring_5(A,b)\) and
\[
 \Gamma_N=\Gamma(R_N,b_N),\qquad b_N(x,y)=\exp(2\pi i xy/N).
\]
In particular \(\Gamma_2=\mathsf P_5\).

\subsection{Removing unused local coordinates}
For \(C\leq\prod_i A_i\), set \(B_i=\pi_i C\) and \(K_i=C\cap A_i\). Let \(C'\) be the image of \(C\) in \(\prod_i B_i/K_i\). Consider the local isometries
\begin{equation}\label{eq:quotient}
 \ket{u+K_i}\longmapsto
 |K_i|^{-1/2}\sum_{k\in K_i}\ket{u+k}.
\end{equation}
Their tensor product maps \(\ket{C'}\) to \(\ket C\), since \(\prod_iK_i\leq C\) and all fibers have size \(\prod_i|K_i|\). The image code projects onto every quotient alphabet. If an image word is supported at \(i\), subtract single-site words in the other \(K_j\) from a lift. What remains is in \(K_i\), so the image word is zero. Hence the complement projection is injective. The cut rank at \(i\) is \(|B_i/K_i|\), either by counting row supports or by the subgroup rank formula. Thus \eqref{eq:quotient} realizes precisely the effective support. Its marginal is maximally mixed there by \lem{lem:cuts}.

\subsection{Rigidity against an arbitrary stabilizer target}
Every pair of parties of \(\Gamma(A,b)\) is maximally mixed by \eqref{eq:triple}, since each pair is contained in a consecutive triple and any two measurement labels are uniform. With \(d=|A|\), the stabilizer expansion of that triple is
\begin{equation}\label{eq:paulitriple}
 \rho_{i-1,i,i+1}
 =d^{-3}\sum_{v\in A} Z_v\otimes X(v)\otimes Z_v,
\end{equation}
where \(Z_v=Z(b(v,\cdot))\). Indeed the two outside zero labels force both endpoint translations to vanish. Only the middle translation remains and its stabilizer scalar is one.

\begin{lemma}[Rigidity of the pentagon]\label{lem:pentagon}
Any party-local unitary taking \(\Gamma(A,b)\) to a pure Pauli stabilizer state on alphabets of size \(d\) induces local isomorphisms of Pauli labels preserving the commutators.
\end{lemma}
\begin{proof}
There is no nontrivial target stabilizer supported on two or fewer parties by \eqref{eq:cuts}. A consecutive triple has rank \(d^2\) by its complement, hence exactly \(d\) supported labels. These project injectively onto each of its three parties. Distinct Pauli lines give orthogonal operators in the Hilbert--Schmidt inner product. Consequently both the source and target expansions have \(d\) independent terms in each mode, absorbing the scalars into one mode.

For this case of three-way uniqueness~\cite{Kruskal}, contract one mode of \(\sum_j u_j\otimes v_j\otimes w_j\). The resulting space is spanned by \(v_j\otimes w_j\). In bases extending the two independent families the rank of a combination is the number of nonzero coefficients. Thus its only product lines are the displayed ones. This identifies those lines up to permutation and comparing coefficients identifies the first family as well.

Apply this observation to the operator triples under conjugation. Varying the center in \eqref{eq:paulitriple} shows that all \(X\) and \(Z\) lines map to target Pauli lines. They generate the projective Pauli group. The two groups have the same order \(d^2\), so the commutator-preserving injection is onto.
\end{proof}

\begin{lemma}[Local label maps]\label{lem:labelmap}
On an odd cycle of length at least five, a family of local homomorphisms \(E_i:A\oplus A\to A'\oplus A'\) taking the relations \(z_i=x_{i-1}+x_{i+1}\) into the analogous relations has \(E_i=\diag(P,P)\) for a single homomorphism \(P:A\to A'\).
\end{lemma}
\begin{proof}
Write the four blocks as \(P_i,Q_i,R_i,S_i\) in row order. The required identity is
\begin{align*}
 R_ix_i+S_i(x_{i-1}+x_{i+1})
 &=\sum_{j=i\pm1}\bigl(P_jx_j+Q_j(x_{j-1}+x_{j+1})\bigr).
\end{align*}
The two variables at distance two force all \(Q_j=0\). The central variable then forces \(R_i=0\). Finally \(S_i=P_{i-1}=P_{i+1}\), giving a constant map by oddness.
\end{proof}

\subsection{A hyperbolicity test}
Call \(b\) \emph{hyperbolic} if \(A=U\oplus W\) and the two restrictions to \(U\times U\) and \(W\times W\) are identically one. Perfectness identifies \(W\) with \(\wh U\) by the cross-pairing. This splitting into isotropic summands differs from the orthogonal splitting of \thm{thm:ring}.

\begin{theorem}\label{thm:css}
The state \(\Gamma(A,b)\) has a subgroup-code representative under party-local unitaries if and only if \(b\) is hyperbolic. If \(N\) is even, no positive power of \(\Gamma_N\) has such a representative.
\end{theorem}
\begin{proof}
Compress any proposed code by \eqref{eq:quotient}. Its labels are \(C'\oplus(C')^\perp\). Local projection \(p_i:(a,\chi)\mapsto(a,1)\) preserves these relations globally, is idempotent and satisfies
\[
 \Omega(p_i u,v)\Omega(u,p_i v)=\Omega(u,v).
\]
Pull it back through \lem{lem:pentagon}. By \lem{lem:labelmap} it becomes \(\diag(P,P)\) for a common idempotent \(P\). The commutator equality becomes
\begin{equation}\label{eq:cssproj}
 b(Pu,v)b(u,Pv)=b(u,v).
\end{equation}
It forces both \(\im P\) and \(\ker P\) to be isotropic. They are complementary.

Conversely, use coordinates \((u,\chi)\in U\oplus\wh U\). The product of edge phases is \(\prod_i\chi_i(u_{i-1}+u_{i+1})\). Fourier transforming each character register imposes \(v_i=u_{i-1}+u_{i+1}\) with constant positive amplitude. These equations define a subgroup.

For \(\Gamma_N^m\) the pairing is the dot product on \(R_N^m\) in the exponent. Every group homomorphism is \(R_N\)-linear, so \eqref{eq:cssproj} requires \(P+P\tv=I_m\). Its diagonal is impossible modulo two.
\end{proof}

\subsection{Limits of restrictions}
The following elementary special case of minimum-vector rigidity~\cite{KN} also rules out converging sequences of local filters with unbounded condition numbers.

\begin{lemma}\label{lem:closure}
Let normalized \(X,Y\) have equal corresponding effective dimensions and maximally mixed marginals on those supports. If a sequence of restrictions of \(X\) converges to \(Y\) in coefficient norm, then \(X\plu Y\).
\end{lemma}
\begin{proof}
Restrict the domains and project the ranges onto effective supports. Eventually every local map is invertible since all target one-party flattenings have full rank. Apply singular value decompositions and take convergent subsequences of the unitary factors. In these bases \(z_k=D_k w_k\) with \(w_k\to w\plu X,\ z_k\to z\plu Y\), and \(D_k\) diagonal with positive entries \(s_{a,k}=\prod_i s_{i,a_i,k}\). The limiting single-site distributions of \(z,w\) are uniform. Hence for each \(k\),
\[
 \sum_a(|z_a|^2-|w_a|^2)\log s_{a,k}=0,
\]
because the logarithm splits by party. A coordinate supported on only one of \(w,z\) contributes a term tending to \(+\infty\). On common support the limit is
\[
 (|z_a|^2-|w_a|^2)\log(|z_a|/|w_a|)\geq0,
\]
and elsewhere it is zero. Finiteness forces equal supports and moduli. Thus \(s_{a,k}\to1\) on the support, whence \(z=w\).
\end{proof}

For even \(N\) and \(m\geq1\), \(\Gamma_N^{2m}\) and \(\code_{\Gamma_N}^m\) agree at every spectral point. Their effective local dimensions are \(N^{2m}\). By \thm{thm:css} and \lem{lem:closure}, neither is a coefficient-norm limit of restrictions of the other. In particular neither exact restriction is possible. The same reasoning applies to \eqref{eq:noncancel} for all the indicated odd cycles.
\section{Which copy transformations work uniformly?}\label{sec:class}
Fix \(N\geq2\). Here and in \app{sec:stable}, a \emph{uniform} assertion quantifies over all finite nonempty labelled party sets, all local groups with \(E\mid N\), and all pure stabilizer states on them. Spectral assertions require at least two parties. Implementing operations may depend on the state. The necessity results use five or two separately labelled parties. They do not assert necessity for every fixed input or for every prescribed party count.

\subsection{Testing singular couplings}
For a symmetric \(m\times m\) matrix \(M\) over \(R_N\), write
\[
 A_M=R_N^m/\ker M,\qquad b_M([x],[y])=\exp(2\pi i x\tv My/N).
\]
This is a perfect symmetric pairing, since \(\ker M\) is precisely the radical before taking the quotient. On \(\Gamma_N\) formula~\eqref{eq:qM} gives
\begin{equation}\label{eq:coupledcycle}
 \Phi_M(\Gamma_N)=N^{-5m/2}\sum_{x_1,\ldots,x_5\in R_N^m}
 \exp\Bigl(\frac{2\pi i}{N}\sum_i x_i\tv Mx_{i+1}\Bigr)\ket{x_1,\ldots,x_5}.
\end{equation}
The phase is constant on cosets of \(\ker M\) at each party. In normalized uniform coset vectors this is \(\Gamma(A_M,b_M)\). These vectors span the effective supports by \lem{lem:triple}.

\begin{lemma}[Lifting a quotient isometry]\label{lem:lift}
If the perfect pairings associated with \(M,M'\) of the same size are isometric, then \(U\tv M'U=M\) for some \(U\in\GL_m(R_N)\).
\end{lemma}
\begin{proof}
Let \(f\) be the isometry and \(\pi,\pi'\) the quotients. Lift the images of standard basis vectors to obtain \(U_0\) with \(\pi'U_0=f\pi\). Group homomorphisms here are automatically \(R_N\)-linear. Pairing preservation already gives the desired matrix identity, but \(U_0\) may be singular.

For each prime \(p\mid N\), let \(K_p,K_p'\) be the images of the two kernels in \(\F_p^m\). These are images of kernels over \(R_N\). For example, for \(N=9,M=[3]\) the kernel image modulo three is zero although the reduced matrix vanishes. Reduction of \(f\) modulo \(p\) is an isomorphism of the quotient spaces by \(K_p,K_p'\). Keep the induced lift on a complement of \(K_p\) and replace the restriction to \(K_p\) by an isomorphism onto \(K_p'\). This produces an invertible map differing from the reduction of \(U_0\) by columns in \(K_p'\).

Lift the correcting columns to \(\ker M'\) and combine them over the primes with Chinese remainder coefficients that equal one at the chosen prime and zero at the others. The corrected \(U\) still lifts \(f\), and is invertible modulo every prime divisor, hence over \(R_N\).
\end{proof}

\begin{theorem}[Local equivalence]\label{thm:uniform}
For symmetric matrices of the same size, \(\Phi_M(T)\plu\Phi_{M'}(T)\) uniformly if and only if \(M,M'\) are congruent over \(R_N\). When true, the equivalences can all be realized by party-local Cliffords.
\end{theorem}
\begin{proof}
Congruence suffices by \lem{lem:cong}. For necessity take \(T=\Gamma_N\). Apply \prop{prop:isometry} to the effective supports in \eqref{eq:coupledcycle} and lift by \lem{lem:lift}.
\end{proof}

\begin{theorem}[Uniform subgroup-code criterion]\label{thm:uniformcss}
The coupled state \(\Phi_M(T)\) has a subgroup-code representative uniformly if and only if \(b_M\) is hyperbolic, equivalently if and only if \(M\) is congruent to
\begin{equation}\label{eq:hyper}
  \bigoplus_{\ell=1}^r t_\ell K\ \oplus\ 0_{m-2r},
  \qquad 2r\leq m,\quad t_\ell\mid N,\quad t_\ell>0 .
\end{equation}
The positive construction is Clifford, including the zero blocks.
\end{theorem}
\begin{proof}
Use \eqref{eq:coupledcycle} and \thm{thm:css} for necessity. In the hyperbolic case write \(A_M=P\oplus\wh P\) with its evaluation pairing. Choose invariant factors \(P=\bigoplus_{\ell=1}^r\Z/d_\ell\Z\), with \(r=\max_{p\mid N}\dim_{\F_p}P/pP\). Since \(A_M\) is generated by \(m\) elements, \(2r\leq m\). Taking \(t_\ell=N/d_\ell\), the quotient pairing of \(t_\ell K\) is the standard hyperbolic pairing of two cyclic groups of order \(d_\ell\). Use \lem{lem:lift} on the resulting form of size \(m\). Conversely for \(tK\) transform the second register as in \eqref{eq:FT}. The code is exactly
\(\{(a,\chi):a\in D,\ \chi|_D=B(a,\cdot)^t\}\).
A zero block gives copies of \(\ket D\).
\end{proof}

\subsection{Sharp phase-twist counts}
For \(u\in R_N^\times\) define
\begin{equation}\label{eq:kappa}
 \kappa_N(u)=
 \begin{cases}
 1 &\text{if \(u\) is a square modulo \(N\)},\\
 4 &\text{if \(4\mid N\) and \(u\equiv3\pmod 4\)},\\
 2 &\text{otherwise}.
 \end{cases}
\end{equation}

\begin{theorem}\label{thm:kappa}
For \(m\geq1\), the equivalence \(T^m\plu(T^{[u]})^m\) holds uniformly exactly when \(\kappa_N(u)\mid m\). It then holds by party-local Cliffords.
\end{theorem}
\begin{proof}
For a square use its square root. A unit in the third case is a sum of two squares. For odd prime powers use \lem{lem:four}. For the \(2\)-part, if it exceeds two, the allowed residues modulo eight are \(1,5\), represented by \(1^2+0^2,1^2+2^2\). Lift the odd coordinate as in that lemma. Modulo two the claim is immediate. Use the two-column matrix there, or the four-column one for the second case. Repeat blocks.

For necessity, \thm{thm:uniform} gives \(U\tv U=uI_m\). Determinants force \(u\) to be a square for odd \(m\). If \(4\mid N\), a congruence invariant modulo four is
\begin{equation}\label{eq:gausssum}
 \mathfrak g(M)=\sum_{v\in\F_2^m}\mathrm i^{\widetilde v\tv M\widetilde v},
 \qquad \mathrm i^2=-1 .
\end{equation}
Changing the integral lift by \(2w\) changes the exponent by a multiple of four, and an invertible matrix permutes the summands. For \(u\equiv3\bmod4\) the two sums are \((1+\mathrm i)^m\) and \((1-\mathrm i)^m\). Equality requires \(4\mid m\).
\end{proof}

Thus even a single input, \(\Gamma_4\), obstructs conjugation on one, two or three copies by arbitrary party-local unitaries.

\subsection{Mixtures of a state, its conjugate and its code}
Set \(\kappa=\kappa_N(-1)\). For nonnegative integers \(a,b,c\), let
\[
 P_T(a,b,c)=T^a\otimes\BT^{\,b}\otimes\CT^c,\qquad
 l=a+b+2c,\quad \nu=b+c.
\]
Use primes for a second triple.
\begin{theorem}\label{thm:mix}
The two products are uniformly equivalent under party-local unitaries, or equivalently uniformly under party-local Cliffords, precisely when
\begin{equation}\label{eq:mix}
 l=l',\qquad \nu\equiv\nu'\pmod\kappa,\qquad
 \text{if \(2\mid N\), then }(a+b=0)\Longleftrightarrow(a'+b'=0).
\end{equation}
\end{theorem}
\begin{proof}
For odd \(N\) the columns \((1,1)\), \((1/2,-1/2)\) take \(\diag(1,-1)\) by congruence to \(K\). Thus each label code can be expanded into a conjugate pair. For even \(N\), if a copy of either sign is available, use it as the catalyst in the reverse of \eqref{eq:cat} or its conjugate to expand every code. Otherwise both products consist of codes alone and agree. In the expanded case there are \(l\) copies, with \(\nu\) or \(\nu'\) negative signs. Change signs in blocks of \(\kappa\) using \thm{thm:kappa}.

Conversely, the one-party dimensions at the pentagon test give \(N^l=N^{l'}\). If \(l=0\) the claim is immediate. The two matrices of the form \(I_a\oplus(-I_b)\oplus K^{\oplus c}\) must be congruent. The determinant is \((-1)^\nu\), so when \(-1\) is a nonsquare the parities agree. Modulo two this form is alternating exactly for \(a+b=0\). Finally if \(4\mid N\), \eqref{eq:gausssum} gives
\[
 (1+\mathrm i)^a(1-\mathrm i)^b2^c=(1+\mathrm i)^l\mathrm i^{-\nu}
\]
on the first matrix and likewise on the second. This gives equality of \(\nu,\nu'\) modulo four.
\end{proof}

\begin{table}[tb]
\centering
\caption{Smallest uniform positive copy counts for two different tasks. The last column permits any finite abelian subgroup code.}
\label{tab:twists}
\begin{tabular}{@{}lcc@{}}
\toprule
Exponent bound & Conjugation & Subgroup-code representative\\
\midrule
Odd \(N\), \(-1\) square & 1 & 2\\
Odd \(N\), \(-1\) nonsquare & 2 & 4\\
\(N\equiv2\pmod4\) & \(\kappa_N(-1)\) & none\\
\(4\mid N\) & 4 & none\\
\bottomrule
\end{tabular}
\end{table}

For the last column of \tabref{tab:twists}, a hyperbolic representative for \(I_m\) must in \eqref{eq:hyper} have no zeros and only unit \(t_\ell\), so \(m\) is even and rescaling gives \(K^{\oplus m/2}\). Apply \thm{thm:mix}. For unrestricted exponents the least positive \(c\) with \(T^{2c+1}\cliff T\otimes\CT^c\) uniformly is four. With \(\BT\) on the right it is three. Indeed, taking \(4\mid N\) forces respectively \(4\mid c\) and \(4\mid c+1\), and the constructions above achieve both.
\section{Spectral equivalence and four-copy stabilization}\label{sec:stable}

Congruence allows one copy-index change of basis. Spectral equality permits separate changes on the two sides of the matrix. We make this distinction precise, and then identify what survives under taking arbitrarily many copies. The underlying decompositions are related to the classical theory of forms on finite groups~\cite{Wall}. We give the ring arguments needed here.

\begin{theorem}[Left-right equivalence]\label{thm:lr}
For fixed same-size symmetric \(M,M'\) over \(R_N\), the following are equivalent.
\begin{enumerate}
\item \(F(\Phi_M(T))=F(\Phi_{M'}(T))\) uniformly in \(T\) and \(F\).
\item All corresponding cut ranks agree uniformly in \(T\).
\item \(M'=PMQ\) for invertible \(P,Q\) over \(R_N\).
\end{enumerate}
\end{theorem}
\begin{proof}
For the third implication back to the first, use \eqref{eq:polM}. The label code of \(\Phi_M(T)\) consists of
\[
 (h,\chi)\in D^m\oplus\wh G^{\,m},
 \quad \chi_j|_D=B((Mh)_j,\cdot),\quad j=1,\ldots,m .
\]
The index \(j\) here denotes a copy. The map \((h,\chi)\mapsto(Q^{-1}h,P\chi)\), where
\((P\chi)_j=\prod_k\chi_k^{P_{jk}}\), identifies this code with the code for \(M'\), since \(M'Q^{-1}=PM\). This is a party-local basis permutation on the code alphabet. It need not preserve the Pauli commutators of the original state. Apply \thm{thm:spectrum} to both states and take positive square roots. Cut ranks then agree, giving the second assertion.

To recover the matrices from ranks, test every \(t\in R_N\) on the bipartite state
\[
 T_t=N^{-1}\sum_{x,y\in R_N}\exp(2\pi i txy/N)\ket{x,y}.
\]
The rows of the coupled flattening are characters indexed by \(tMx\), so the rank is \(|\im(tM)|\). For each \(p^e\Vert N\), reduce to \(\Z/p^e\Z\). Elementary row and column operations give a diagonal with entries \(p^{a_i}\), where \(0\leq a_i\leq e\) and \(a_i=e\) denotes zero. Indeed, choose an entry of minimum valuation, normalize its unit part and use it to clear its column and row. Recursion terminates. With \((x)_+=\max(x,0)\),
\begin{equation}\label{eq:elementary}
 v_p|\im(p^k M)|=\sum_{i=1}^m(e-a_i-k)_+,\qquad 0\leq k\leq e.
\end{equation}
Consecutive differences recover the counts below each valuation threshold. Thus the diagonal factors agree at each prime power, and the Chinese remainder theorem supplies \(P,Q\).
\end{proof}

If \(\Sigma=\diag(d_1,\ldots,d_m)\) is a left-right diagonal form with \(d_i\mid N\), allowing \(d_i=N\) for zero, then
\begin{equation}\label{eq:specdiag}
 F(\Phi_M(T))=\prod_{i=1}^m F(T^{[d_i]}).
\end{equation}
For a zero entry \(q^N\) is a character, giving the support code up to local Paulis. If \(M\) is invertible, the value is \(F(T)^m\). The uniform quantifier in \thm{thm:lr} is essential. The proof uses a family of inputs to infer the elementary divisors. It supplies no general criterion from cut ranks alone for two individually specified states.

\subsection{A parity invariant at each power of two}
When \(2^e\Vert N\) with \(e>0\), reduce \(M\) to \(R=\Z/2^e\Z\). For \(0\leq a<e\) put
\begin{equation}\label{eq:eps}
 \epsilon_a(M)=
 \mathbf 1\{\exists x\in R^m:\ Mx\in2^aR^m,\quad x\tv Mx\not\equiv0\pmod {2^{a+1}}\}.
\end{equation}
It is a congruence invariant by change of variables. Also \(\epsilon_a(M^{\oplus k})=\epsilon_a(M)\) for every \(k\geq1\), by padding a witness with zeros or summing the congruences.

\begin{lemma}[Splitting by valuation]\label{lem:layers}
Over \(\Z/p^e\Z\), every symmetric matrix is congruent to
\begin{equation}\label{eq:layers}
 \bigoplus_{a=0}^{e-1}p^a M_a\ \oplus\ 0,
\end{equation}
where a nonempty \(M_a\) is symmetric invertible modulo \(p^{e-a}\). Its size is the multiplicity of valuation \(a\) in \eqref{eq:elementary}. At \(p=2\), \(\epsilon_a(M)=1\) exactly when \(M_a\bmod2\) is nonalternating, treating an empty block as alternating.
\end{lemma}
\begin{proof}
Factor out the minimum valuation. A unit diagonal entry splits off a line. If all diagonal entries are nonunits, a unit off the diagonal gives an invertible principal \(2\times2\) block. Given such an invertible block \(A\), a triangular basis change replaces the remaining block \(C\) by \(C-B\tv A^{-1}B\), where \(B\) is the off-diagonal block. Recurse and collect terms, obtaining the sizes by left-right reduction. In \eqref{eq:eps}, for a layer \(j<a\) one must have \(x_j\in 2^{a-j}R^{\dim M_j}\). Its self-pairing is divisible by \(2^{2a-j}\). Higher layers vanish modulo \(2^{a+1}\) as well. The stated test on layer \(a\) follows.
\end{proof}

\subsection{Even unimodular blocks}
We write \(\cong\) for matrix congruence in this subsection.
\begin{lemma}\label{lem:even}
If \(A\) is symmetric invertible of size \(b\) over \(\Z/2^e\Z\) with all self-pairings even, then \(b\) is even, \(A\cong-A\) and \(A\oplus A\cong K^{\oplus b}\).
\end{lemma}
\begin{proof}
Modulo two the pairing is perfect alternating and splits into planes. For the sign change choose a symmetric integral lift. Start with \(V=I\) and maintain \(C=V\tv AV=-A+2^k D\), where the diagonal of \(D\) is even. Initially \(k=1,D=A\). Replace \(V\) by \(V(I+2^k X)\). The error divided by \(2^k\) becomes
\[
 D+X\tv C+CX+2^k X\tv CX .
\]
Choose \(Y=CX\bmod2\) with \(Y_{ij}+Y_{ji}=D_{ij}\bmod2\) off the diagonal and \(Y_{ii}=D_{ii}/2\bmod2\). Invertibility modulo two permits this. The off-diagonal error entries are now even. The diagonal entries are multiples of four since \(C\) has even self-pairings. Division by two gives the induction at \(k+1\). This proves the sign change.

In \(A\oplus(-A)\) use \(v_i=(e_i,e_i)\), \(w_i=(A^{-1}e_i,0)\). The Gram matrix is
\(\left(\begin{smallmatrix}0&I\\I&A^{-1}\end{smallmatrix}\right)\).
The inverse also has even self-pairings by substituting \(A^{-1}y\) into the form of \(A\). Thus \(A^{-1}=B+B\tv\) for a matrix \(B\), by splitting each off-diagonal pair and halving the diagonal entries. Replacing the column family \(w\) by \(w-vB\) clears the last block.
\end{proof}

\begin{lemma}[Four-copy forms]\label{lem:fourforms}
For an invertible symmetric \(A\) of size \(r\) over a prime-power ring,
\[
 A^{\oplus4}\cong
 \begin{cases}
 K^{\oplus 2r} & p=2,\ A\bmod 2\text{ alternating},\\
 I_{4r} &\text{otherwise}.
 \end{cases}
 \qquad
 A^{\oplus4}\oplus[u]\cong I_{4r}\oplus[u]\quad(u\text{ a unit}).
\]
\end{lemma}
\begin{proof}
At odd primes, if no diagonal unit exists, the sum of basis vectors at a unit cross-entry has unit norm. Splitting off such lines diagonalizes the form into units. Four copies of each unit are congruent to \(I_4\) by \lem{lem:four}.

For \(p=2\), split off unit lines until only an even block of size \(b\) remains. By \lem{lem:even}, four copies reduce to \(I_{4(r-b)}\oplus K^{\oplus2b}\). To remove the planes when a unit line remains, use
\begin{equation}\label{eq:matrixcat}
 [1]\oplus K^{\oplus4}\cong I_9 .
\end{equation}
Indeed the substitution in \thm{thm:catalyst} has Gram matrix \((-K)\oplus[1]\) for the form \(\diag(1,1,-1)\), and negating one coordinate changes \(-K\) to \(K\). Start from \(I_5\oplus(-I_4)\cong I_9\) by \lem{lem:four} and process four pairs while retaining a line. Since \(b\) is even, \eqref{eq:matrixcat} removes all planes in groups of four. If \(r=b\), adding one line achieves the same effect. For a general unit line multiply the entire form by \(u^{-1}\), use the result with \([1]\), then scale back and apply \(uI_{4r}\cong I_{4r}\).
\end{proof}

\begin{theorem}[Finite stabilization]\label{thm:stable}
Some positive integer \(k\) satisfies \(\Phi_M(T)^k\plu\Phi_{M'}(T)^k\) uniformly if and only if \(M,M'\) are left-right equivalent and all the invariants \eqref{eq:eps} agree. Whenever possible, four copies suffice by party-local Cliffords.
\end{theorem}
\begin{proof}
By \thm{thm:uniform}, the repeated matrices must be congruent. Every elementary-divisor multiplicity is multiplied by \(k\), and the Boolean invariants are unchanged. Conversely \lem{lem:layers} gives matching sizes at each valuation. The parity tests at two ensure matching types. Apply \lem{lem:fourforms} to each layer, lift the invertible transformation modulo \(p^{e-a}\) to one modulo \(p^e\), and restore \(p^a\). The lift stays invertible modulo \(p\). Match zero blocks by identity and combine by the Chinese remainder theorem. This gives congruence after four copies, as required.
\end{proof}

\begin{corollary}\label{cor:stable}
For the diagonal \(\Sigma\) of \eqref{eq:specdiag},
\[
 \Phi_M(T)^4\otimes\Phi_\Sigma(T)\cliff\Phi_\Sigma(T)^5.
\]
For invertible \(M\), \(\Phi_M(T)^4\otimes T\cliff T^{4m+1}\). A positive power of the coupled state admits a subgroup-code representative uniformly exactly when all \(\epsilon_a(M)\) vanish, a vacuous condition for odd \(N\). Again four copies suffice.
\end{corollary}
\begin{proof}
In each nonempty layer borrow one unit line of the corresponding diagonal layer of \(\Sigma\). Apply the last assertion of \lem{lem:fourforms} on each side, restore the valuation and combine. For invertible \(M\) only the unit layer is present and \([1]\) suffices. A nonzero \(\epsilon_a\) precludes any power of the form \eqref{eq:hyper}. Conversely at two the vanishing test produces hyperbolic layers after four copies. At odd primes \(I_2\cong-I_2\) by \lem{lem:four}, and \([1]\oplus[-1]\cong K\). Thus \(I_4\cong K\oplus K\). A unit multiple of \(K\) is congruent to \(K\) by rescaling one coordinate. Aligning the layers with the \(d_i\) gives \(M^{\oplus4}\cong\bigoplus_i(d_i K\oplus d_i K)\) over \(R_N\). Use \thm{thm:uniformcss}.
\end{proof}
\section{Exact restriction rates with bounded overhead}\label{sec:rates}
Fix \(s=|J|\) parties after any merging. For nonzero tensors define
\begin{equation}\label{eq:rate}
 R(X\to Y)=\sup\{m/n:\ n\geq1,\ m\geq0,\ X^n\rest Y^m,\ n,m\text{ integers}\}.
\end{equation}
We allow arbitrary local linear maps and impose no lower bound on success probability. For a nonproduct target the maximal output count at input length \(n\) is finite by a positive target cut logarithm. This count is superadditive by products, so the supremum equals the limit of the output-to-input ratios. For product targets the rate is infinite. An equivalence consuming and returning a catalyst becomes useful here only after we show how to obtain the first catalyst from the source.

\subsection{Which targets are attainable at all?}
\begin{lemma}\label{lem:attain}
For nonzero \(X,Y\), some \(k\geq0\) has \(X^k\rest Y\) if and only if every cut of rank one on \(X\) has rank one on \(Y\). For target dimensions \(d_i\) one can take
\(k\leq(s-1)\sum_i\lceil\log d_i\rceil\).
\end{lemma}
\begin{proof}
Necessity follows from multiplicativity of cut ranks. For distinct \(i,j\), let \(q_{ij}\) be the maximum rank of a matrix obtained by contracting a separate covector at each other party. We claim
\begin{equation}\label{eq:pairrank}
 r_X(A)\leq\prod_{i\in A,\ j\notin A}q_{ij}.
\end{equation}
For any multilinear map \(f:\prod_{i=1}^k V_i\to W\), write \(m_i\) for the largest rank as a linear map in argument \(i\) after fixing all others. Then
\(\dim\Span\im f\leq\prod_i m_i\).
Indeed, unless \(f=0\), fix \(m_1\) vectors with independent images for some choice of the other arguments. A nonvanishing minor ensures that they span the image in the first argument on a dense open set of choices. The sum of the spans of the \(m_1\) restricted maps is closed, so contains all values by continuity. Induct on \(k\), since fixing an argument does not increase the remaining ranks. Apply this bound to the contractions of \(A^c\) into the space on \(A\). For each resulting one-argument rank, transpose that flattening and apply the bound to contractions on \(A\). This gives \eqref{eq:pairrank}.

Connect \(i,j\) when \(q_{ij}\geq2\). Every cut between components has rank one, so \(Y\) splits over components by successive rank-one factorizations. One copy of \(X\) supplies a binary wire on any edge by product contraction followed by matrix restriction. Contracting the two adjacent indices at each internal vertex of a path joins the wires. Choose a root and spanning tree in each component. At most \((s-1)\lceil\log d_i\rceil\) copies supply a wire of dimension at least \(d_i\) from the root to \(i\). Truncate each to \(d_i\), then let the root use the entries of the target component as a local coefficient array. This constructs \(Y\) within the claimed bound.
\end{proof}

\subsection{From flat marginals to large wires}
The next bound uses the flat nonzero Schmidt spectra in \lem{lem:cuts}. It will eliminate the dependence on the local dimensions.
\begin{lemma}\label{lem:assist}
Suppose \(X\) is a unit vector with flat nonzero Schmidt spectrum across every cut. Let \(q_*=\min_{A:i\in A,\,j\notin A}r_X(A)\). Product contractions of the other parties on \(X^k\) can leave a matrix of rank at least \(q_*^k/2^{s-2}\).
\end{lemma}
\begin{proof}
At each other party independently sample a covector with independent entries, each zero with probability \(1/2\) and otherwise \(\sqrt2\) times a uniformly chosen fourth root of unity. For the associated column \(v\), its moments give
\[
 \E\prj v=I,\qquad \E(\prj v)^{\otimes2}=I+\mathsf{Swap}.
\]
Indeed the entries have mean and unconjugated second moment zero, second absolute moment one and fourth absolute moment two. Write \(Z\) for the remaining bipartite matrix. The first identity gives \(\E\norm Z_F^2=1\). For the second, expand the purity as a trace with a swap on \(i\) in two copies. At each helper the choice of swap or identity records membership in \(A\). Consequently
\begin{align}
 \E\tr((ZZ^*)^2)&=\sum_{A:i\in A,\,j\notin A}\bigl(\tr(\rho_A(X)^2)\bigr)^k
 \leq 2^{s-2}q_*^{-k}.\label{eq:purity}
\end{align}
For the maximum resulting rank \(r\), Cauchy--Schwarz on squared singular values gives \(\norm Z_F^4\leq r\tr((ZZ^*)^2)\). The expectation on the left is at least one. This proves existence of a fixed product contraction with the desired rank.
\end{proof}

\subsection{A tree of cuts and its use for preparation}
The function \(h_T\) is symmetric, nonnegative, zero on trivial cuts and submodular. Indeed \eqref{eq:cuts} gives
\(h_T(A)=\sum_{i\in A}\log|G_i|-\log|L_A|\).
The relations \(L_A+L_B\subseteq L_{A\cup B}\) and \(L_A\cap L_B=L_{A\cap B}\) imply
\[
 h_T(A)+h_T(B)\geq h_T(A\cup B)+h_T(A\cap B).
\]
We include the cut-tree argument for symmetric submodular functions, following the principle of Gomory--Hu trees~\cite{GH,SYMSUB}.

\begin{lemma}\label{lem:tree}
Every symmetric submodular \(h\) on a finite nonempty \(J\) has a tree on \(J\) such that removing an edge \(ij\) gives a minimum \(i,j\)-separating cut for \(h\).
\end{lemma}
\begin{proof}
Let \(\lambda(i,j)\) be the minimum separating value. Maintain a tree whose vertices are blocks of a partition, initially one block. For each adjacent pair \(B,C\), require the tree cut to have value \(\lambda(u,v)\) for all \(u\in B,v\in C\).

In a nonsingleton block \(B\), choose \(a,b\) minimizing \(\lambda\) among distinct pairs there. Take a minimum cut \(A\) containing \(a\) and omitting \(b\). Each branch \(Y\) of the tree with \(B\) removed contains an adjacent block. Pick \(v\) in that block. If \(v\in A\), then \(A\cap Y\) separates \(v\) from \(B\), so by the invariant \(h(A\cap Y)\geq h(Y)\). Submodularity gives \(h(A\cup Y)\leq h(A)\), and we replace \(A\) by \(A\cup Y\). Otherwise apply this reasoning to \(A^c\) and remove \(Y\) from \(A\). The branches are disjoint, and these changes preserve minimality.

Split \(B\) into \(A\cap B,B\setminus A\), join them and reattach each branch on its assigned side. All older cuts persist. For two separated elements of \(B\), their minimum is at least \(\lambda(a,b)\) by choice and at most \(h(A)=\lambda(a,b)\). Thus the invariant holds. Iterate until every block is a singleton.
\end{proof}

\begin{lemma}\label{lem:assemble}
For a tree on \(J\) and a nonzero tensor \(Y\), wires of dimensions \(r_Y(A_e)\) on its edges suffice by restriction to prepare \(Y\). Here \(A_e\) is either side after deleting edge \(e\).
\end{lemma}
\begin{proof}
Root the tree. For a subtree \(A\) rooted at \(v\) let \(U_A\) be the span of contractions of \(Y\) against its complement. It has dimension \(r_Y(A)\). If \(A_1,\ldots,A_t\) are the child subtrees, then
\[
 U_A\subseteq \mathcal H_v\otimes U_{A_1}\otimes\cdots\otimes U_{A_t}.
\]
Indeed the projections on the disjoint \(U_{A_i}\) each preserve \(Y\), as does their product. Contract the complement of \(A\). Choose bases of the spaces \(U_A\) using \(Y\) at the root. Expand each basis in the indicated tensor product. The expansion coefficients are the local maps, and each edge shares precisely the summation index for the child basis. The expansion at the root recovers \(Y\).
\end{proof}

\begin{theorem}[Dimension-independent overhead]\label{thm:overhead}
Put \(K(s)=(s-1)\lceil(s-1)/2\rceil\). Every \(s\)-party stabilizer state satisfies
\begin{equation}\label{eq:startup}
 \CT^{K(s)}\rest T.
\end{equation}
For all \(n\geq1\),
\begin{equation}\label{eq:overhead}
 T^{2n+3}\rest\CT^n,\qquad \CT^{n+1+K(s)}\rest T^{2n}.
\end{equation}
\end{theorem}
\begin{proof}
For \(s=1\) the preparation is local. Otherwise take a cut tree of \(h_{\CT}=2h_T\). On edge \(ij\) write \(r=r_T(A_e)\). The minimum separating rank of \(\CT\) is \(r^2\). If \(r=1\) the wire is free. Otherwise with \(k=\lceil(s-1)/2\rceil\) the rank from \lem{lem:assist} is at least \(r^{2k}/2^{s-2}\geq r\), since \(r\geq2\) and \(2k-1\geq s-2\). Allocate disjoint copies for each edge, truncate and apply \lem{lem:assemble}.

To prove \eqref{eq:overhead}, choose \(N=4E\) in \thm{thm:mix} and take \(r,r'\in\{0,1,2,3\}\) with \(r\equiv-n\), \(r'\equiv n+1\bmod4\). Then
\begin{align*}
 T^{2n+3}&\cliff\CT^n\otimes T^{3-r}\otimes\BT^{\,r},\\
 \CT^{n+1}\otimes T&\cliff T^{2n+3-r'}\otimes\BT^{\,r'}.
\end{align*}
Supply the last input \(T\) using \eqref{eq:startup}. Restrict the spare nonzero factors to scalars.
\end{proof}

\begin{corollary}\label{cor:rates}
For nonproduct stabilizer states \(T,U\) on the same parties,
\begin{align}
 R(T\to\CT)&=\tfrac12,\quad R(\CT\to T)=2,\quad R(T\to\BT)=1,\label{eq:rates}\\
 R(T\to U)&=R(\CT\to\code_U).\label{eq:rate2}
\end{align}
\end{corollary}
\begin{proof}
The lower bounds follow from \eqref{eq:overhead} and \thm{thm:conjugate}. Any cut of positive \(h_T\) gives matching upper bounds by \eqref{eq:squarecut}. Rates compose supermultiplicatively by taking powers to align intermediate counts. Compose through the codes and then through the states in reverse roles to prove \eqref{eq:rate2}.
\end{proof}

More generally for a stabilizer source \(X\) and any nonproduct target \(Y\), let \(\lambda=\min_{A:h_Y(A)>0}h_X(A)/h_Y(A)\). Then
\[
 \frac{\lambda}{s-1}\leq R(X\to Y)\leq\lambda.
\]
The upper bound is immediate. For \(\lambda>0\), take the cut tree of \(h_X\). For each edge with \(h_Y(A_e)>0\) spend \(\lceil(nh_Y(A_e)+s-2)/h_X(A_e)\rceil\) copies of \(X\). Lemmas~\ref{lem:assist} and~\ref{lem:assemble} give \(Y^n\) at total cost at most \(n(s-1)/\lambda+O_{X,Y,s}(1)\).

\subsection{Rank, border rank and subrank}
For \(s\geq2\), tensor rank is the least \(q\) with \(D_J(q)\rest X\), and subrank the greatest \(q\) with \(X\rest D_J(q)\). Border rank uses the coefficient-norm closure of tensors of rank at most \(q\). Each is monotone under restriction, by continuity for border rank. For each of these three functions \(M\), the limit \(\widetilde M(X)=\lim_{k\to\infty}M(X^k)^{1/k}\) exists by submultiplicativity for the two ranks, and supermultiplicativity and a cut upper bound for subrank. Equations~\eqref{eq:nine} and~\eqref{eq:startup} give
\[
 M(\CT^{4b})\leq M(T^{8b+1})\leq M(\CT^{4b+K(s)}).
\]
Taking roots and passing to the limit gives \(\widetilde M(T)^2=\widetilde M(\CT)\) for all three.
\section{Sums of restrictions beyond individual cut tests}\label{sec:apps}

\subsection{The exact information in pairwise price comparisons}
For a nonempty proper subset \(A\), write
\begin{equation}\label{eq:weights}
 w_x(A)=\frac{\sqrt{2\pi}}2\,\E_g
 \Bigl(\min_{i\in A}\ip g{x_i}-\max_{j\notin A}\ip g{x_j}\Bigr)_+.
\end{equation}
These weights are nonnegative and invariant under complement by \(g\mapsto-g\). They sum to \(W(S)\) for \(S=\{x_j\}\), by partitioning the projected range into threshold intervals. Consequently \(p_T(x)=\mathcal I_x(h_T)=\sum_A w_x(A)h_T(A)\). For stabilizer states \(T,U\) and \(\lambda\geq0\), the inequalities \(h_T(A)\geq\lambda h_U(A)\) for all cuts imply \(p_T(x)\geq\lambda p_U(x)\) for all placements. Conversely, in any positive dimension one can place \(A,A^c\) at two points one unit apart to recover each inequality. Thus linear price comparisons of two stabilizer states have exactly the information of all their cut comparisons.

Write \(\Price_d(X;x)=\sup_H H(X;x)\), with systems on the whole flat. Under the existence and code inputs of \sect{sec:price},
\[
 \Price_d(T\otimes Z;x)=p_T(x)+\Price_d(Z;x)
\]
for a stabilizer \(T\) and any colocated \(Z\). Only the term independent of the system passes through the supremum. A measurable average of prices on \(T\) likewise gives \(p_T(x)\), without implying that the exponential of an average is additive on direct sums.

\subsection{The extra information in ordinary sums}
Let \(T=\sum_{\alpha=1}^{\ell} X_\alpha\) with \(Y_\alpha\rest X_\alpha\), and suppose \(T,Y_\alpha\) are stabilizer states up to nonzero scalar. If the output set \(S\) has positive diameter, then
\begin{equation}\label{eq:sum}
 2^{p_T(x)/W(S)}\ \leq\ \sum_{\alpha=1}^{\ell}
 2^{p_{Y_\alpha}(x^{(\alpha)})/W(S)} .
\end{equation}
Indeed, adding the coordinate blocks at each output site restricts \(\bigoplus_\alpha X_\alpha\) to \(T\), so \(F_S(T)\leq\sum_\alpha F_S(X_\alpha)\). Auxiliary sites used to prepare one term may be included in \(x^{(\alpha)}\), with trivial extra output factors. Compatibility bounds \(H(X_\alpha;x)\) by the corresponding resource price. The denominator remains the width of the common output set. This use of a spectral point exploits additivity before taking logarithms.

\subsection{An exponential gap for ordinary sums}\label{sec:pentcost}
Consider \(T=\Gamma_N\), \(N\geq2\). It has no single-copy subgroup-code representative. A nontrivial cyclic group cannot split as \(U\oplus\wh U\), since reduction at a prime dividing \(|U|\) would need at least two generators. Apply \thm{thm:css}. Every pair is maximally mixed, so
\begin{equation}\label{eq:pentranks}
 r_T(A)=N^{\min(|A|,5-|A|)} .
\end{equation}
For \(m\geq1\) and \(0\leq p\leq2m\) integral, consider the path of four wires in \figref{fig:path}, given by
\begin{equation}\label{eq:Y}
\begin{aligned}
 Y_{m,p}={}&D_{12}(N^m)\otimes D_{45}(N^m)\\
 &{}\otimes D_{23}(N^p)\otimes D_{34}(N^{2m-p}).
\end{aligned}
\end{equation}
We use \(D_{ij}\) for \(D_{\{i,j\}}\). Each operation below respects the original five parties.
\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
 group/.style={draw=black!33,fill=black!4,line width=0.35pt,rounded corners=2.5pt},
 party/.style={circle,fill=white,draw=black!85,line width=0.6pt,minimum size=0.46cm,inner sep=0pt,font=\small},
 cut/.style={draw=teal!75!black,densely dashed,line width=0.8pt}]
\draw[group] (-0.36,-0.38) rectangle (1.86,0.38);
\draw[group] (3.04,-0.38) rectangle (3.76,0.38);
\draw[group] (4.94,-0.38) rectangle (7.16,0.38);
\draw[black!85,line width=0.7pt] (0,0)--(6.8,0);
\foreach \a in {2.45,4.35} {
  \draw[cut] (\a,-0.75)--(\a,0.42);
}
\foreach \i/\x in {1/0,2/1.5,3/3.4,4/5.3,5/6.8} {
 \node[party] at (\x,0) {\i};
}
\foreach \x/\power in {0.75/m,2.45/p,4.35/{2m-p},6.05/m} {
 \node[font=\small] at (\x,0.68) {\(N^{\power}\)};
}
\node[font=\small] at (0.75,-0.76) {\(A\) at \(0\)};
\node[font=\small] at (3.4,-0.76) {\(3\) at \(1\)};
\node[font=\small] at (6.05,-0.76) {\(C\) at \(2\)};
\end{tikzpicture}
\caption{The path resource \(Y_{m,p}\). The two dashed cuts separate the end pairs \(A=\{1,2\}\) and \(C=\{4,5\}\). Moving capacity from one inner edge to the other leaves the total geometric price unchanged. At least one end has rank at most \(N^m\), whereas the target has rank \(N^{2m}\) at both ends.}
\label{fig:path}
\ifbrief\Description{Five consecutive parties are joined by wires. Parties one and two share the left site, party three is at the middle site, and four and five share the right site. The two inner wires have dimensions N to the power p and N to the power two m minus p.}\fi
\end{figure}

\begin{theorem}[Exact sum complexity]\label{thm:sum}
The minimum \(\ell\) for which \(T^m=\sum_{\alpha=1}^{\ell}V_\alpha\), each \(V_\alpha\) a restriction of some \(Y_{m,p_\alpha}\), is \(N^m\). The necessary inequalities obtained by summing ranks separately on each cut require exactly two terms.
\end{theorem}

For an explanation by spectral geometry, place the five parties at \(0,0,1,2,2\). This only relaxes the operations in a lower bound. The width is two. The two unit intervals both see a cut of rank \(N^2\), while the two outer wires in \eqref{eq:Y} have zero price. The grouped spectral point of \sect{sec:price} gives
\[
 F_S(T)=N^2,\qquad F_S(Y_{m,p})=N^m.
\]
An ordinary sum is a restriction of a direct sum. Hence \(N^{2m}\leq\ell N^m\). We give an independent proof which will also locate the finite-length correction to a rate.

\begin{lemma}[Two end supports]\label{lem:ends}
Let a normalized three-party tensor \(V\) have marginal \(I_D/D\) at both ends \(A,C\). In any ordinary sum \(V=\sum_\alpha V_\alpha\),
\begin{equation}\label{eq:ends}
 D\leq\sum_\alpha\min\{r_{V_\alpha}(A),r_{V_\alpha}(C)\}.
\end{equation}
\end{lemma}
\begin{proof}
Assign each term to the end of smaller rank, breaking ties arbitrarily. At each end let \(P_A,P_C\) project onto the sum of the assigned supports, tensored with identities elsewhere. Then \((I-P_A)(I-P_C)V=0\). The projections commute and \(I-(I-P_A)(I-P_C)\leq P_A+P_C\). The expectation on \(V\) is bounded by the sum of the two local support dimensions divided by \(D\). Bound each dimension by the sum of its assigned ranks.
\end{proof}

\begin{proof}[Proof of \thm{thm:sum}]
Take \(A=\{1,2\}, C=\{4,5\}\), leaving party 3 in the middle. Then \(D=N^{2m}\). The end ranks of \eqref{eq:Y} are \(N^p,N^{2m-p}\), so the smaller rank of a restriction is at most \(N^m\). Apply \eqref{eq:ends}.

For achievability add a shared label \(D_{234}(N^m)\) to \(Y_{m,m}\). Index the four consecutive path edges by \(a,b,c,d\in B=R_N^m\), and the common label by \(y\in B\). Write \(\omega=\exp(2\pi\mathrm i/N)\). The five local maps in order are
\begin{equation}\label{eq:five}
\begin{aligned}
 \ket a&\mapsto\ket a,\\
 \ket{a,b,y}&\mapsto\mathbf 1_{a=y}\,\omega^{a\cdot b}\ket b,\\
 \ket{b,c,y}&\mapsto\omega^{b\cdot c}\ket c,\\
 \ket{c,d,y}&\mapsto\omega^{c\cdot(d-y)}\ket{d-y},\\
 \ket d&\mapsto \sum_{e\in B}\omega^{d\cdot e}\ket e.
\end{aligned}
\end{equation}
Multiply one map by \(N^{-5m/2}\) for normalization. Party 3 simply contracts its \(y\) register with the all-ones covector. Each output \((a,b,c,d-y,e)\) has a unique surviving input with \(y=a\). Since \(d\cdot e=(d-y)\cdot e+e\cdot a\), the phase closes the cycle. Expanding the shared label gives exactly \(N^m\) allowed summands.

If a cut splits \(\{2,3,4\}\), at least one inner edge crosses. Either \(Y_{m,0}\) or \(Y_{m,2m}\) puts an \(N^{2m}\)-wire there. If it does not split these parties, the outer wires already meet the required rank. Thus the two extreme terms pass every cut inequality. One term fails on at least one of \(A,C\).
\end{proof}

\subsection{An exact rate and its logarithmic correction}
Let \(U_N\) be a direct sum at the three middle parties. Attaching two outer wires gives the source \(X_N\) defined by
\begin{align}
 U_N&=(D_{23}(N^2)\otimes\unit_4)
 \oplus_{234}(\unit_2\otimes D_{34}(N^2)),\label{eq:UN}\\
 X_N&=D_{12}(N)\otimes U_N\otimes D_{45}(N).\label{eq:X}
\end{align}
Here \(\unit_j\) denotes the one-dimensional unit. Write \(M_N(n)\) for the largest \(m\) with \(X_N^n\rest\Gamma_N^m\). Set \(L=\log N\).

\begin{theorem}\label{thm:ratepent}
For fixed \(N\geq2\),
\begin{align}
 M_N(n)&=\frac{L+1}{2L}n-\frac{\log n}{4L}+O_N(1),\label{eq:block}\\
 R(X_N\to\Gamma_N)&=\frac{L+1}{2L}.\label{eq:XN}
\end{align}
The minimum individual cut upper bound on this rate is one.
\end{theorem}
\begin{proof}
Expand the \(n\) middle choices before applying the output maps. Choosing the first block \(j\) times gives \(\binom nj\) embedded copies of \(Y_{n,2j}\). By \lem{lem:ends},
\begin{align}
 N^{2m}
 &\leq\sum_{j=0}^n\binom nj N^{2\min(j,n-j)}\label{eq:sumN}\\
 &\leq N^n\binom n{\lfloor n/2\rfloor}
       \sum_{j=0}^n N^{-2|j-n/2|}.\notag
\end{align}
The last sum is bounded in \(n\). Stirling's formula gives
\(\log\binom n{\lfloor n/2\rfloor}=n-\tfrac12\log n+O(1)\).

For even \(n\), retain the balanced blocks. The three parties know the same block index, so local permutations produce the shared label of size \(B_n=\binom n{n/2}\) together with \(D_{23}(N^n)\) and \(D_{34}(N^n)\). Take
\[
 m=\left\lfloor\frac{n+\log_N B_n}{2}\right\rfloor.
\]
Then \(m\leq n\) and \(B_nN^{n-m}\geq N^m\). Reserve an \(N^m\)-wire from each inner edge. On the two remaining \(N^{n-m}\)-wires, the local map \(\ket{a,b}\mapsto\mathbf 1_{a=b}\ket a\) at party 3 creates a second shared label. Combine it with the block label, truncate to \(N^m\), and truncate both outer wires. Equation~\eqref{eq:five} now applies. For odd \(n\) discard one source copy. This proves \eqref{eq:block} and \eqref{eq:XN}.

For any cut splitting the middle triple at least one block supplies rank \(N^2\). Otherwise the outer edges suffice as before. At the singleton \(\{1\}\) the two ranks agree at \(N\), proving the cut assertion.
\end{proof}

The spectral proof of the leading upper bound uses that the middle triple occupies \emph{all} three distinct sites after grouping. Thus the direct sum in \eqref{eq:UN} is a full direct sum there and \(F_S(X_N)=2N\), giving \(N^{2m}\leq(2N)^n\). No additivity for partial direct sums at five separate sites is used. Equation~\eqref{eq:sumN} is stronger at finite length and uses no existence theorem for spectral flats.

\subsection{A planar separation on the regular pentagon}
Place the five parties in cyclic order on a regular pentagon of side one and let \(\tau=(1+\sqrt5)/2\). The planar width is half the perimeter, so \(W(S)=5/2\). Write \(u_1\geq\cdots\geq u_5\) for the sorted projections on \(g\). By \eqref{eq:pentranks} the threshold integral before the Gaussian factor is
\[
 (u_1+u_2-u_4-u_5)\log N.
\]
By symmetry it suffices to average \(u_1+u_2\). The two leading vertices may be chosen adjacent. Their maximum sum is the support function of the set of adjacent vertex sums, a rotated pentagon dilated by \(2\cos(\pi/5)=\tau\) about the center. Thus
\begin{equation}\label{eq:regpent}
 H(\Gamma_N;x)=(5\tau/2)\log N,\qquad F_S(\Gamma_N)=N^\tau.
\end{equation}

For each of the five maximum matchings \(M\) of the cycle let \(Y_M=\bigotimes_{e\in M}D_e(N)\), and put \(Z_N=\bigoplus_M Y_M\), using all five parties in the direct sum. A singleton is covered by a matching. For two adjacent vertices choose the two edges leading outward. For two nonadjacent vertices choose edges leading to distinct outside vertices. In either case a matching crosses the cut twice, so \(\max_M r_{Y_M}(A)\geq r_{\Gamma_N}(A)\) on every cut.

Each matching has price \(2\log N\). Hence \(F_S(Z_N)=5N^{4/5}\), smaller than \(N^\tau\) exactly for integral \(N\geq8\). Indeed \(\tau>8/5\) and \(8^4>5^5\), while \(\tau<89/55\) and \(7^9<5^{11}\). In this range \(Z_N\) cannot restrict to \(\Gamma_N\). Equation~\eqref{eq:sum} also shows that a sum representing \(\Gamma_N^m\) by restrictions of tensors \(Y_M^m\) needs at least \(N^{(\tau-4/5)m}\) terms. For the rate one obtains
\begin{equation}\label{eq:planar}
 \frac25\leq R(Z_N\to\Gamma_N)\leq
 \frac{(4/5)\log N+\log 5}{\tau\log N}.
\end{equation}
For the lower bound select each matching once from five copies. Each cycle edge then occurs exactly twice, giving two full cycle networks. On each network apply the Fourier matrix with entries \(N^{-1/2}\exp(2\pi ixy/N)\) at one end of each wire, and at each vertex identify its two indices by the equality map. The output phase is the product of the cycle edge weights. Adjust the common nonzero scalar at one party. This yields two copies of \(\Gamma_N\). Unlike \eqref{eq:XN}, the bounds in \eqref{eq:planar} need not be tight.
\section{Computing the Gaussian cut integral}\label{sec:computation}
We use the binary encoding of cyclic group orders and of translation, frequency and phase coordinates of stabilizer generators. The placement coordinates are rational. The algorithm computes the integral for the exact input. The geometric interpretation as a spectral price uses \thm{thm:gaussian}.

\subsection{A cut-rank oracle}
By \eqref{eq:cuts}, one needs the order of a projected subgroup. This can be done by integer normal forms~\cite{Kannan}. Here is a direct elimination avoiding factorization. For vectors \(v_j\) generating a subgroup of \(\prod_\ell\Z/n_\ell\Z\), set \(d_1=\gcd(n_1,v_{1,1},v_{2,1},\ldots)\). The first projection has order \(n_1/d_1\). Use extended Euclid to find a combination \(v\) with first coordinate \(d_1\bmod n_1\), taking zero if \(d_1=n_1\). The kernel is generated by
\begin{equation}\label{eq:elim}
 v_j-(v_{j,1}/d_1)v,\qquad (n_1/d_1)v.
\end{equation}
Indeed, after subtracting these differences, the coefficient of \(v\) must be divisible by \(n_1/d_1\). Drop the zero coordinate and recurse, multiplying the image sizes. The list grows by at most one per step and coordinates can always be reduced. The algorithm has polynomial bit complexity.

\ifbrief\else
Even the pure-state promise can be checked in this complexity. First check pairwise commutativity by \eqref{eq:comm}. In a commuting group, perform \eqref{eq:elim} on translation and frequency coordinates, implementing combinations by actual Pauli products. With \(\zeta=\exp(2\pi\mathrm i/(2E))\), let \(P(a,f,t)=\zeta^t X(a)Z(\chi_f)\) and \(c(f,b)=\sum_\ell(2E/n_\ell) f_\ell b_\ell\bmod 2E\). Then
\begin{align*}
 P(a,f,t)P(b,g,u)&=P(a+b,f+g,t+u+c(f,b)),\\
 P(a,f,t)^k&=P(ka,kf,kt+\tbinom k2 c(f,a)),\qquad k\in\Z.
\end{align*}
The last phase coordinate includes the displayed cocycle. After all labels are eliminated the remaining generators generate the scalar kernel. Require this kernel to be trivial and the product of label image sizes to equal \(|G|\). The projector trace in \lem{lem:cuts} proves necessity and sufficiency.
\fi

\subsection{A polytope and its edge increments}
Write \(h=h_T\). By \eqref{eq:cuts}, \(h\) is the difference of the modular function \(\log|G_A|\) and the supermodular function \(\log|L_A|\). Indeed \(L_A+L_B\subseteq L_{A\cup B}\) and \(L_A\cap L_B=L_{A\cap B}\). Thus \(h\) is submodular. We use the greedy vectors of Edmonds and the Lov\'asz extension~\cite{Edmonds,Lovasz}.

For a permutation \(\sigma\), let \(A_k^\sigma\) be its first \(k\) indices and define
\[
 b^\sigma_{\sigma(k)}=h(A_k^\sigma)-h(A_{k-1}^\sigma),
 \qquad v_\sigma=\sum_j b_j^\sigma x_j .
\]
Let \(I_x(g)=\int_\R h(A_{g,t})\dd t\). For \(u_j=\ip g{x_j}\) sorted in descending order \(\pi\), we have
\begin{equation}\label{eq:lovasz}
\begin{aligned}
 I_x(g)&=\sum_{k<|J|}h(A_k^\pi)(u_{\pi(k)}-u_{\pi(k+1)})\\
       &=\ip g{v_\pi}=\max_\sigma\ip g{v_\sigma}.
\end{aligned}
\end{equation}
The first two equalities follow by interval lengths and telescoping. For any subset \(A\), submodularity gives \(\sum_{j\in A}b_j^\sigma\leq h(A)\), since replacing preceding indices by only those in \(A\) increases each marginal increment. Also \(\sum_j b_j^\sigma=0\). Summing by parts in order \(\pi\) proves the maximum formula. The polytope \(\conv\{v_\sigma\}\) is centrally symmetric since \(I_x\) is even. Its normalized mean width is twice the price. Continuity in \(x\), translation invariance and positive homogeneity follow.

For \(i,j\notin A\) distinct, abbreviate \(A\cup\{i\}\) by \(Ai\). Put
\begin{equation}\label{eq:increment}
\begin{aligned}
 \lambda_{ij}(A)&=h(Ai)+h(Aj)-h(A)-h(Aij)\\
 &=\log[L_{Aij}:L_{Ai}+L_{Aj}].
\end{aligned}
\end{equation}
The equality follows by counting the intersection \(L_A\). Equivalently the index is \(r_T(Ai)r_T(Aj)/(r_T(A)r_T(Aij))\). Thus every increment is the logarithm of a positive integer.

\subsection{Chords in the plane}
\begin{theorem}\label{thm:chord}
For distinct planar points with no three collinear, let \(A_{ij}\) consist of the other points strictly on either chosen side of the line through \(x_i,x_j\). Then
\begin{equation}\label{eq:chords}
 H(T;x)=\tfrac12\sum_{i<j}\norm{x_i-x_j}\lambda_{ij}(A_{ij}).
\end{equation}
There is a polynomial-time exact expression of this form also for arbitrary rational planar placements.
\end{theorem}
\begin{proof}
Let \(e=(\cos\theta,\sin\theta)\) and \(t=e'\). Polar coordinates give \(\E\norm g=\sqrt{\pi/2}\) in the plane, so the price equals \(\tfrac14\int_0^{2\pi} I_x(e)\dd\theta\). On each interval of constant order, \(I_x(e)=e\cdot v_\pi\) and \(t'=-e\). Integrating and summing gives at every change of order the contribution \((v_+-v_-)\cdot t\).

For adjacent indices \(i,j\) with \(i\) first before the change and prefix \(A\), subtract the two greedy vectors to get
\[
 v_+-v_-=\lambda_{ij}(A)(x_j-x_i).
\]
The crossing orientation gives \((x_j-x_i)\cdot t=\norm{x_i-x_j}\). Parallel chords changing at the same angle are disjoint swaps at distinct heights. Each pair swaps twice in a full turn, and the two complementary side sets give the same increment by symmetry of \(h\). This proves \eqref{eq:chords}.

For degeneracies use \(x_i(\eta)=x_i+\eta(i,i^2)\) for \(\eta\downarrow0\). The oriented area of any triple has nonzero quadratic coefficient. Its first nonzero coefficient gives the limiting side. Use these sides and the original lengths by continuity. There are \(O(|J|^3)\) rational sign tests and \(O(|J|^2)\) rank queries. Each summand is a square root of a nonnegative rational times a logarithm of an integer, with a factor of \(1/2\). Exact output means this finite expression.
\end{proof}

\ifbrief\else
\subsection{Higher-dimensional walls}
For \(d\geq2\) suppose the points are distinct with no three collinear. On \(H_{ij}=(x_i-x_j)^\perp\) let \(g_{ij}\) be standard Gaussian in its induced Euclidean structure. Put \(A_{ij}(g)=\{k\ne i,j:\ip g{x_k}>\ip g{x_i}\}\). Then
\begin{equation}\label{eq:walls}
 H(T;x)=\tfrac12\sum_{i<j}\norm{x_i-x_j}\,
 \E_{g_{ij}}\lambda_{ij}(A_{ij}(g_{ij})).
\end{equation}
To see this, decompose the space by the distinct hyperplanes \(H_{ij}\). In a chamber with order \(\pi\), the standard Gaussian density \(\phi_d\) satisfies
\(\operatorname{div}(v_\pi\phi_d)=-I_x(g)\phi_d\).
Integrate on that chamber intersected with the radius-\(R\) ball. Its boundary is piecewise smooth, and the spherical flux vanishes as \(O(R^{d-1}\exp(-R^2/2))\). Shared faces have opposite outward normals. With \(n\) pointing from the minus chamber to the plus chamber, the negative flux sum equals
\((v_+-v_-)\cdot n\,\phi_d\). For a swap from \(i,j\) to \(j,i\), take \(n=(x_j-x_i)/\norm{x_j-x_i}\). The contribution is therefore positive with coefficient \(\lambda_{ij}(A_{ij}(g))\norm{x_i-x_j}\).

Intersections of distinct walls have codimension at least two and zero surface measure. Coincident walls correspond to parallel chords. Outside the lower-dimensional intersections, their ties are disjoint pairs at different heights, since a shared endpoint or a triple tie there would give collinearity. Their greedy-vector jumps add independently. On each wall \(\phi_d\) is its standard Gaussian density divided by \(\sqrt{2\pi}\). Summation, followed by multiplication by \(\sqrt{2\pi}/2\), proves \eqref{eq:walls}.

\begin{theorem}[Relative approximation]\label{thm:fpras}
For arbitrary dimension, rational positions and generator input, there is a randomized algorithm which for \(0<\eps\leq1,\ 0<\delta<1/2\) outputs \(\wh H\) satisfying
\[
 \Pr\{|\wh H-H(T;x)|\leq\eps H(T;x)\}\geq1-\delta .
\]
Bit complexity is polynomial in the binary input length, \(\eps^{-1}\) and \(\log(1/\delta)\). In the exact Gaussian model \(O(\eps^{-2}\log(1/\delta))\) independent vectors suffice, with an absolute constant.
\end{theorem}
The proof in \app{app:random} includes the zero test and random-bit implementation. The key is that the maximum in \eqref{eq:lovasz} is an even support function, so the largest slope is at most its scaled Gaussian mean.
\fi
\section{The subgroup-code input over the complex numbers}\label{app:code}
For a self-contained account of the reduction's dependencies, we derive the complex case of the Gaussian cut theorem of~\cite[Theorem A.1]{Arithmetic} from the shared-label law \eqref{eq:shared} and joint convexity of placements~\cite[Proposition 3.3]{Geometry}. We follow the segment and projection-order argument of~\cite[Appendix A]{Arithmetic}. Complex characters let us diagonalize the translations directly. The copying estimate is the one in~\cite[Proposition 5.2]{Geometry}. We include the interpolation step to specify exactly which limit operations are justified.

\subsection{Moving and copying labels}
Moving one index of dimension \(q\) is a restriction using a \(q\)-wire to the new site and a contraction at the old site. In both directions this gives
\[
 |H(U;x)-H(U;y)|\leq\sum_j\norm{x_j-y_j}\log q_j
\]
for a nonzero tensor with index dimensions \(q_j\). Along a common translation the price is convex and bounded above on the whole line, since one can prepare at one site and send the other indices out. It is constant. By convexity at placements \(kx/(k-1)\) and \(ky\), with weights \(1-1/k\) and \(1/k\), and by continuity,
\begin{equation}\label{eq:stretch}
 H(U;x+y)\leq H(U;x)+\limsup_{k\to\infty}H(U;ky)/k .
\end{equation}
This argument assumes no homogeneity for arbitrary \(U\).

A label with \(q\) possible values is \emph{readable} on a set \(P\) if the local bases there are partitioned into label blocks, and every nonzero entry has the same label on those sites. Appending the label in a separate register at the same site is a local embedding with a left inverse. Write \(U_V^+\) for adding copies at a finite set \(V\). We claim
\begin{equation}\label{eq:copy}
 H(U_V^+)\leq H(U)+[W(P\cup V)-W(P)]\log q .
\end{equation}

It suffices to add a single site \(z\) at a time. A single existing reader needs just a wire. For \(r=|P|\geq2\) label the readers \(1,\ldots,r\). Denote the existing common label by \(h\), the new one by \(w\), and auxiliary labels at the readers by \(v_j\), all in \(\{0,\ldots,q-1\}\). Start with \(U\otimes D_{P\cup\{z\}}(L)\), where \(L=2r(q-1)+1\). The extra common label chooses one of \(L\) distinct complex interpolation points. At reader 1, at each reader \(j\geq2\), and at \(z\), generate sums over the new local registers with respective monomial exponents
\[
 q-1-h+(r-1)v_1,\qquad q-1-v_j,\qquad w .
\]
The total degree is at most \(L-1\). Including interpolation weights at the first site extracts the coefficient of degree \(r(q-1)\) by local maps. It selects precisely
\[
 w=h+\sum_{j=2}^r v_j-(r-1)v_1 .
\]
On this support the nonnegative weight
\[
 (w-h)^2=w^2-h^2-2h\sum_{j=2}^r v_j+2(r-1)hv_1
\]
is a sum of local weights. Multiply by the associated powers of a parameter and specialize at zero. This leaves \(w=h\). On this remaining support,
\(\sum_{j=2}^r v_j^2-(r-1)v_1^2=\sum_{j=2}^r(v_j-v_1)^2\).
A second specialization leaves \(U_{\{z\}}^+\otimes D_P(q)\).

For justification, if a fixed-format tensor polynomial \(Q(t)\) of degree at most \(b\) on \(S_0\) has \(H(Q(t))\leq B\) for nonzero \(t\), then \(Q(0)^k\) is a linear combination of \(bk+1\) evaluations of \(Q(t)^k\) at nonzero points. Direct-sum additivity and restriction yield
\[
 kH(Q(0))\leq kB+W(S_0)\log(bk+1).
\]
The zero-output and one-site cases are immediate. Divide by \(k\) and pass to the limit. Individual local powers can be negative since the total exponent on the support is nonnegative. This proves that both specializations are valid for the inequality.

We have obtained
\(H(U_{\{z\}}^+)+W(P)\log q\leq H(U)+W(P\cup\{z\})\log L\).
Repeat on the combined \(q^k\)-valued label of \(U^k\). Since \(k^{-1}\log(2r(q^k-1)+1)\to\log q\), the one-site claim follows. The width increments telescope. Copying within the convex hull of current readers is therefore free, and an all-ones covector deletes a copy.

\subsection{Copying a code along a segment}
Let \(C\leq\prod_j A_j\) have \(m\) words and set \(H_C(x)=H(\ket C;x)\). Write \(C^V(x)\) for the code tensor with a \emph{single} word \(c\) and copies of each \(c_j\) at every \(x_j+v\), \(v\in V\). We disregard common nonzero scalar factors. For a polytope \(K_0\) write \(h_{K_0}(g)=\max_{x\in K_0}\ip gx\) for its support function and extend \(W\) using \eqref{eq:width}. Both are additive under Minkowski sums. We show
\begin{equation}\label{eq:segment}
 H(C^{\{0,v\}}(x))=H_C(x)+\norm v\log m.
\end{equation}
For the upper bound, split the doubled placement into two copies colocated at each \(x_j\) and displacements \(0,v\). The former costs \(H_C(x)\). Scaling the latter displacements by \(k\) leaves a shared codeword at two sites at distance \(k\norm v\). Apply \eqref{eq:stretch}.

For \(v\ne0\), let \(E_v\) be the left side. Translate \(n\) independent two-layer codes by \(iv\), \(0\leq i<n\), with words \(c_0,\ldots,c_{n-1}\). Each internal layer maps \(\ket{a,b}\) to \(\ket{b-a}\) coordinatewise, giving \(d_i=c_i-c_{i-1}\). Gather the two endpoint words at \(0,nv\) at cost at most \(2\sum_j\norm{x_j}\log|A_j|\). The map from words to \((c_0,d_1,\ldots,d_{n-1})\) is bijective on \(C^n\). For given differences the endpoint tensor is
\[
 \sum_{c\in C}\ket{c,c+\textstyle\sum_i d_i}
 \ \longmapsto\
 \sum_{\chi\in\wh C}\Bigl(\prod_i\chi(d_i)\Bigr)\ket{\chi,\chi}
\]
by conjugate Fourier transforms. Copy the character label to all internal positions. Their convex hull together with the endpoints lies in \([0,nv]+\conv(\{0\}\cup\{x_j\})\), so \eqref{eq:copy} bounds this extra cost independently of \(n\). Each character extends to the ambient product and splits coordinatewise. Conditioned on the copied label, local phases remove every \(\chi(d_i)\). Delete the temporary copies. The output is the long \(m\)-wire and \(n-1\) independent codes. Thus
\[
 n\norm v\log m+(n-1)H_C(x)\leq nE_v+O(1).
\]
Division by \(n\) proves the lower bound. For \(v=0\) one copies locally.

For a Minkowski sum \(Z\) of finitely many segments with vertex set \(\mathcal V\), iteration gives
\begin{equation}\label{eq:zono}
 H(C^{\mathcal V}(x))=H_C(x)+W(Z)\log m.
\end{equation}
At each step the copied support is a subgroup of the same order. The convex hull of the endpoint sums is \(Z\), so any redundant copies can be deleted or recovered for free.

\subsection{Encoding in projection order}
Set \(f(A)=\log|\pi_A C|\). In any order, let \(S_j\) precede \(j\). For a feasible prefix the possible symbols at \(j\) form a coset of \(\pi_j\ker(\pi_{S_j}|_C)\), of size \(m_j=|\pi_{S_j\cup\{j\}}C|/|\pi_{S_j} C|\). Number the elements within each coset by \(1,\ldots,m_j\). This digit is readable from the symbol alone. A decoder with the prefix knows the coset and recovers the symbol from the digit. Induction gives a bijection of words with the product of digit sets.

Order \(u_j=\ip g{x_j}\) decreasingly, with fixed tie breaking. Put \(a_j(g)=f(S_j\cup\{j\})-f(S_j)\). We show
\begin{equation}\label{eq:ord}
 H_C(x)=\sqrt{2\pi}\,\E_g\sum_j a_j(g)u_j .
\end{equation}
The zero-dimensional case is immediate. Form the arrangement orthogonal to all nonzero differences \(x_i-x_j\) and add coordinate hyperplanes. For one normal \(w\) per distinct hyperplane sum the segments \([-w,w]\) to obtain a full-dimensional zonotope \(Z\). Every open chamber exposes a single vertex \(v\). Distinct chambers select opposite endpoints of some segment and hence different exposed vertices, as a maximizing sum requires every summand to maximize. Dilate so that \(h_Z(g)>\max_j|u_j|\) for nonzero \(g\). Write \(\Gamma_v\) for the chamber and \(a_j^v\) for its digit lengths.

For a label readable at \(p+t\mathcal V\), its copying cost per bit to \((t+1)v+Q\) is bounded by the increase in width \(D_{v,t}(p,Q)\) on adding those sites. The support-function increment is
\[
 [t(\ip gv-h_Z(g))+\ip g{v-p}+h_Q(g)]_+.
\]
Outside \(\Gamma_v\) this tends to zero off the walls. It is dominated by \(\norm g\max_{q\in Q}\norm{v-p+q}\). Thus
\[
 \lim_{t\to\infty}D_{v,t}(p,Q)=\sqrt{2\pi}\,
 \E_g\mathbf 1_{\Gamma_v}(g)[h_Z(g)-\ip gp+h_Q(g)]_+ .
\]

Starting with \(C^{t\mathcal V}(x)\), copy the digit of each symbol \(j\) for each vertex order from \(x_j+t\mathcal V\) to \((t+1)v\). Every destination can reconstruct the whole word. Deleting the other registers gives
\[
 (t+1)W(Z)f(J)\leq H_C(x)+tW(Z)f(J)+\sum_{v,j}a_j^vD_{v,t}(x_j,\{0\}).
\]
The limiting integrand on \(\Gamma_v\) is \(h_Z(g)-u_j\). Since \(\sum_j a_j^v=f(J)\), cancellation gives the lower bound in \eqref{eq:ord}.

Conversely start with a complete shared word at \(t\mathcal V\). For each \(v,j\) copy the digit to \((t+1)v+Q_{v,j}\), where \(Q_{v,j}\) contains the positions of \(j\) and its successors in the order at \(v\). Every destination symbol receives its full digit prefix. Decode and delete the old registers. This gives
\[
 H_C(x)+(t+1)W(Z)f(J)\leq tW(Z)f(J)+\sum_{v,j}a_j^vD_{v,t}(0,Q_{v,j}).
\]
On \(\Gamma_v\), \(h_{Q_{v,j}}(g)=u_j\), so the limiting integrand is \(h_Z(g)+u_j\). This gives the opposite bound. Every original word contributes exactly once in both constructions.

Finally, summation by parts gives
\[
 \sum_j a_j(g)u_j=f(J)\min_j u_j+
 \int_{\min u_j}^{\max u_j} f(A_{g,t})\dd t.
\]
Average with the identity for \(-g\) and reverse the threshold. The integrand becomes \(f(A)+f(A^c)-f(J)=\log r_{\ket C}(A)\) by \prop{prop:phase}, and vanishes outside the projected range. Thus \(H_C(x)=\mathcal I_x(h_{\ket C})\), as\linebreak needed.
\section{Commutation matrices and radical subgroups}\label{app:tuples}
We make explicit the obstruction in the language of~\cite[Theorems 6 and 7, Appendix H]{EKK}. Throughout the binary calculation \(V=\F_2^m\), \(B\) is invertible symmetric, and \(n\geq5\) is odd. With \(e_i\) the coordinate vectors of \(\F_2^n\), set \(v_i=e_{i-1}+e_{i+1}\).

\subsection{A realizable pair of tuples}
Parameterize the stabilizers of \(\Ring_n[B]\) by \(x\in V^n\). Their signed operators are
\[
 (-1)^{\sum_i x_i\tv B x_{i+1}} X(x)Z(z),\qquad z_i=B(x_{i-1}+x_{i+1}).
\]
The symplectic form in local dot-product coordinates is
\(\omega((x,z),(y,w))=x\tv w+z\tv y\).
The map \(\ell_i(x)=(x_i,B(x_{i-1}+x_{i+1}))\) is onto \(V\oplus V\). Its pullback of \(\omega\) is the local commutation sign exponent with matrix
\begin{equation}\label{eq:tuple}
 C_i(B)=(e_iv_i\tv+v_ie_i\tv)\otimes B .
\end{equation}
Each matrix is alternating of rank \(2m\), and their sum is zero because each edge occurs twice. Its radical is \(\ker\ell_i\). The common kernel is trivial, since \(x_i=0\) is required for every \(i\). Thus
\[
 2\rank[C_1(B)\ \cdots\ C_n(B)]=2nm=\sum_i\rank C_i(B),
\]
as required for an actual stabilizer tuple.

\begin{proposition}\label{prop:tuples}
For invertible symmetric \(B,B'\) of the same size the tuples \((C_i(B))_i,(C_i(B'))_i\) are simultaneously left-right equivalent. They are simultaneously congruent exactly when \(B,B'\) are congruent. In particular \(I_2,K\) give left-right equivalent, noncongruent stabilizer tuples.
\end{proposition}
\begin{proof}
Right multiplication by \(I_n\otimes(B^{-1}B')\) takes every first matrix to the second. Conversely a simultaneous congruence \(S\tv C_i(B')S=C_i(B)\) maps all radicals correspondingly, hence induces a local symplectic isomorphism \(E_i\ell_i=\ell_i'S\) on each quotient. In coordinates for the two pairings, \lem{lem:labelmap} gives the same map on the translation and dual labels. In dot-product coordinates this is \(E_i=\diag(A,F)\), \(FB=B'A\). Symplecticity gives \(A\tv F=I\), so \(A\tv B'A=B\). For the converse take \(S=I_n\otimes A\). The forms \(I_2\) and \(K\) differ in alternation.
\end{proof}

A common orthogonal splitting of the tuple gives a self-adjoint idempotent for all the \(C_i(B)\), the projection onto one summand. Conversely such an idempotent gives its image and kernel as simultaneous orthogonal blocks. Self-adjointness preserves every radical, so the projection induces local symplectically self-adjoint idempotents on the quotients. Their sum by parties preserves the stabilizer label group. Applying \lem{lem:labelmap} gives \(E_i=\diag(A,BAB^{-1})\) with
\[
 A^2=A,\qquad A\tv B=BA.
\]
The common kernel is zero, so a nontrivial projection remains nontrivial in this description. Conversely such an \(A\) gives the common projection \(I_n\otimes A\). Its image is nondegenerate and its kernel the orthogonal complement. This recovers the Clifford obstruction directly from the commutation matrices.

A \emph{neutral} tuple instead admits a splitting into two complementary spaces on each of which every form vanishes. Its projection \(P\) obeys
\[
 C_i(Px,y)+C_i(x,Py)=C_i(x,y)
\]
in bilinear notation. It also preserves the radicals, but now the induced blocks satisfy \(A\tv B+BA=B\). The diagonal of the left side vanishes in characteristic two, forcing \(B\) alternating. Conversely for alternating \(B\), split it into \(K\) planes and put the first layer of each plane into one subspace and the second into the other. This makes all the local forms vanish on each subspace. Thus \(I_2\) gives a non-neutral decomposable tuple, and \(K\) a neutral indecomposable tuple. For \(n=5,B=I_1\) this calculation recovers the non-neutral example of~\cite[Appendix H]{EKK}.

\subsection{What the radicals determine for arbitrary alphabets}
Let \(Z\) be a pure stabilizer state. On \(L_Z\) let \(c_i^Z(u,v)=\Omega_i(\pi_i u,\pi_i v)\) and \(R_i^Z=\rad c_i^Z\), the subgroup pairing trivially with all of \(L_Z\).
\begin{proposition}\label{prop:rads}
If a single group isomorphism \(S:L_X\to L_Y\) carries \(R_i^X\) to \(R_i^Y\) for every party, then \(\code_X\plu\code_Y\) on effective supports and \(F(X)=F(Y)\) for every ordinary spectral point. For qubits, simultaneous left-right equivalence of commutation matrices suffices.
\end{proposition}
\begin{proof}
Put \(L=L_Z\). Perfectness of the commutator and \(|L|=|G|\) imply \(L^{\perp_\Omega}=L\). Write \(B_i=\pi_i L,\ K_i=L\cap V(G_i)\). Then \(B_i^{\perp_{\Omega_i}}=K_i\subseteq B_i\), and \(R_i^Z=(\pi_i|_L)^{-1}(K_i)\). Hence \(L/R_i^Z\simeq B_i/K_i\). By \eqref{eq:quotient} the code on effective supports is represented by the image of \(u\mapsto(u+R_i^Z)_i\). The same \(S\) gives a local alphabet isomorphism at every party and carries one image code onto the other. Use \thm{thm:spectrum}. For binary tuples \(PC_i^XQ=C_i^Y\), all radicals are kernels and \(S=Q^{-1}\) works.
\end{proof}

Separate abstract isomorphisms of the radicals do not suffice. For a four-party shared bit and the product of two independent bits shared on \(12\) and \(34\), normalize both states. All four local radicals have dimension two in each example, yet the rank across \(12\mid34\) is two in the first case and one in the second. Also the matrix action in \prop{prop:rads} is on stabilizer parameters, distinct from the copy indices in \thm{thm:lr}.

If the exponents divide \(N\) and \(c=\kappa_N(-1)\), \thm{thm:mix} gives \(Z^{2c+1}\cliff Z\otimes\code_Z^c\). Under \prop{prop:rads}, replace one code by the other to get
\[
 (X\otimes Y)\otimes X^{2c}\plu (X\otimes Y)\otimes Y^{2c}.
\]
For qubits one can take \(c=1\). For nonproduct inputs \eqref{eq:rate2} gives both directional rates equal to one. In particular \(\Pn^2,\Hn\) have unit rates in both directions, using \(\Hn\cliff\code_{\Pn}\) and the power rule \(R(X^a\to Y^b)=(a/b)R(X\to Y)\). The rule follows by expanding grouped powers in one direction and raising a given restriction to the \(ab\)th power in the other. Equation~\eqref{eq:noncancel} and \lem{lem:closure} still exclude every equal positive block length, even in coefficient-norm closure.
\section{Worked examples and reproducible checks}\label{app:examples}
Write \(\zeta_s=\exp(2\pi\mathrm i/s)\). The following examples test three issues independently. A support subgroup can fail to split, a modular change of variables can leave a character, and even full support can hide all the cut ranks in the phase.

\subsection{An affine support with no group complement}
In \(G=\Z/8\Z\times\Z/4\Z\times\Z/6\Z\) take
\begin{equation}\label{eq:mix1}
 T_1=\tfrac14\sum_{a,b\in\Z/4\Z}\zeta_8^{a^2}\mathrm i^{ab}\ket{2a,b,3(a+b)} .
\end{equation}
The parametrization is injective and changing representatives preserves the phase. Its support \(D\) has order \(16\), while \(G\) has order \(192\) and exponent \(24\). If \(D\) split off as a direct summand one would have \(D\cap4G=4D\). But \(4D=0\) and \((4,0,0)\in D\cap4G\).

The polarization at \((a,b),(u,v)\) is \(\mathrm i^{au+av+bu}\). With standard frequency coordinates \((s,t,w)\), a character at \((2u,v,3(u+v))\) has value \(\mathrm i^{(s+2w)u+(t+2w)v}\). Thus at translation \((2a,b,3(a+b))\) the allowed labels satisfy
\[
 s+2w\equiv a+b\pmod4,\qquad t+2w\equiv a\pmod4.
\]
There are six choices of \(w\), two of \(s\) for each \(w\) and one of \(t\). This gives \(16\cdot12=192\) labels. The local supported label counts are \(2,1,3\), so the singleton cut ranks are \(4,4,2\). Without the phase they are \(2,2,2\). For example at party 1 the support block count in \eqref{eq:phaserank} is \(16/(2\cdot4)=2\) and the cross-character value at \((2,0),(0,b)\) is \((-1)^b\), doubling the rank.

A symmetric cut function on three sites is a linear combination of their three pair separation indicators. For singleton logarithms \((2,2,1)\) the coefficients are \(3/2,1/2,1/2\). Hence
\[
 H(T_1;x)=\tfrac32\norm{x_1-x_2}
             +\tfrac12\norm{x_1-x_3}+\tfrac12\norm{x_2-x_3}.
\]
On an equilateral unit triangle this is \(5/2\), compared with \(3/2\) for the bare support. Merging the first two positions leaves \(\norm{x_1-x_3}\). In \lem{lem:four} one can take \((1,2,3,3)\), whose squared norm is \(23\equiv-1\bmod 24\). In this example it is also \(-1\bmod8\). Acting on the parameter vectors \(a,b\) raises both phase factors to the power \(23\), so the character correction happens to be trivial.

\subsection{A necessary phase correction}
On \(D=G=\Z/4\Z\), take \(q(a)=\zeta_8^{a^2}\). The four-square matrix \(Q\) for \((1,1,1,0)\) has \(Q\tv Q=3I_4\). Nevertheless
\[
 \frac{\prod_i q((Qh)_i)}{\prod_i\ol{q(h_i)}}
   =\zeta_8^{4\sum_i h_i^2}=(-1)^{\sum_i h_i}.
\]
Of \(4^4\) inputs exactly \(128\) require a minus sign, by adding one to the first coordinate. In the same modulus \(\mathfrak g(I_2)=2\mathrm i\) and \(\mathfrak g(-I_2)=-2\mathrm i\). The least uniform conjugation counts at \(N=2,3,4,5,6\) are \(1,2,4,1,2\), respectively. At six the two squares \(1^2+2^2\) suffice but reduction modulo three excludes a single square. The modulo-four sum is used only when \(4\mid N\).

\subsection{Full support and the integer checks}
Now take \(D=G=\Z/6\Z\times\Z/2\Z\times\Z/3\Z\) and \(T_2=\Psi_q\) with
\begin{equation}\label{eq:mix2}
 q(a,b,c)=\zeta_{12}^{a^2}(-1)^{ab}\zeta_3^{ac}.
\end{equation}
The polarization with \((u,v,w)\) is \(\zeta_6^{au}(-1)^{av+bu}\zeta_3^{aw+cu}\). The unique frequency vector at each translation is \((a+3b+2c\bmod6,a\bmod2,a\bmod3)\). Fourier elimination gives \(36\) nonzero entries of amplitude \(1/6\). The cut ranks are \(6,2,3\), with the first cross-character map bijective by the Chinese remainder theorem.

\begin{table}[tb]
\centering
\caption{All cuts of the two examples. The mask is \(\sum_{i\in A}2^{i-1}\). Each tuple lists \(|L_A|\), \(|\pi_A L|\), the rank of the support code, the cross-character image size, and the actual rank.}
\label{tab:examples}
\begin{tabular}{@{}rcc@{}}
\toprule
Mask & \(T_1\), equation~\eqref{eq:mix1} & \(T_2\), equation~\eqref{eq:mix2}\\
\midrule
0 & \((1,1,1,1,1)\)&\((1,1,1,1,1)\)\\
1 & \((2,32,2,2,4)\)&\((1,36,1,6,6)\)\\
2 & \((1,16,2,2,4)\)&\((1,4,1,2,2)\)\\
3 & \((16,64,2,1,2)\)&\((4,36,1,3,3)\)\\
4 & \((3,12,2,1,2)\)&\((1,9,1,3,3)\)\\
5 & \((12,192,2,2,4)\)&\((9,36,1,2,2)\)\\
6 & \((6,96,2,2,4)\)&\((1,36,1,6,6)\)\\
7 & \((192,192,1,1,1)\)&\((36,36,1,1,1)\)\\
\bottomrule
\end{tabular}
\end{table}

For an independent check of \tabref{tab:examples}, put \(G_0=RR^*\) for the unnormalized flattening \(R\) of either phase array. Verify \(\tr G_0=|D|\) and \(rG_0^2=|D|G_0\) for the candidate \(r\). Positivity then forces exactly \(r\) nonzero eigenvalues, all \(|D|/r\). For periods \(s=48,12\) one checks equality by reducing the integer root-count polynomials modulo the cyclotomic polynomial \(X^{s/3}-X^{s/6}+1\). The two counting formulas in \eqref{eq:cuts} and the phase formula \eqref{eq:phaserank} provide additional independent checks. In larger cases, to verify a character correction it suffices to test the quotient in \lem{lem:cong} on a generating set after checking the matrix congruence and invertibility. The same applies to the Fourier support by \eqref{eq:labels}.

\subsection{The fifteen-qubit witness}\label{sec:checks}
The permutation in \eqref{eq:binary}, applied as \(M^{-1}\) with the low bit first, sends inputs \(0,\ldots,7\) to
\[
 (0,5,7,2,3,6,4,1).
\]
The accompanying program checks all 64 input pairs on one edge and all \(8^5=32\,768\) signed amplitudes. For three consecutive parties in the five-cycle, rows \((a,b,c),(x,y,z)\) of the unnormalized sign flattening must have inner product
\[
 q^2\mathbf 1_{a=x}\mathbf 1_{c=z}(-1)^{(b+y)\tv B(a+c)} .
\]
Dividing by \(q^5\) gives \eqref{eq:triple}. The five tests \(I_1,K,I_2,[1]\oplus K,I_3\) check \(2^6+2\cdot4^6+2\cdot8^6=532\,544\) integer entries.

\begin{table}[tb]
\centering
\caption{Local projections computed directly from the binary label equations, for each of \(n=5,7,9\). The dimensions count label-preserving maps and their self-adjoint subspace. The histogram counts idempotents in that subspace by local qubit rank from zero to \(m\).}
\label{tab:idem}
\begin{tabular}{@{}lrrl@{}}
\toprule
Form \(B\) & All maps & Self-adjoint & Idempotents\\
\midrule
\(I_1\)&1&1&\((1,1)\)\\
\(K\)&4&3&\((1,0,1)\)\\
\(I_2\)&4&3&\((1,2,1)\)\\
\([1]\oplus K\) or \(I_3\)&9&6&\((1,4,4,1)\)\\
\(K\oplus K\)&16&10&\((1,0,20,0,1)\)\\
\(I_4\)&16&10&\((1,8,20,8,1)\)\\
\bottomrule
\end{tabular}
\end{table}

For \tabref{tab:idem}, impose preservation of the \(nm\) label generators on arbitrary local \(2m\times2m\) maps, then symplectic self-adjointness, then idempotence. The first two dimensions are \(m^2\) and \(m(m+1)/2\) from \lem{lem:labelmap} and symmetry of \(BA\). The local qubit rank is half the label-map rank. In an alternating four-space there are \(15\cdot8/6=20\) nondegenerate planes by counting ordered symplectic bases. For \(I_4\) there are \(8\cdot4/2=16\) planes with orthonormal bases. The even-weight hyperplane has radical spanned by the all-ones vector and four complements of that line, giving four more perfect alternating planes. As a control, \(n=6,B=K\) has six rank-one choices on one color class, obtained by choosing distinct image and kernel lines. The other class is determined by the adjoint relation. Swapping its two layers splits the cycle.

\paragraph{Scope of the supplementary checks.}
The Python programs use exact arithmetic. For \eqref{eq:five} they check six instances, including all \(94\,140\) output coefficients and every cut. An accompanying Lean 4 development checks the fixed-line normal form, the amplitude identities behind the three-register and four-copy transformations, and the numerical implication of the copy relations for additive log evaluations. A separate development handles binary five-cycle labels and commutation forms. These proofs use an algebraic model of amplitudes. The Hilbert space interpretation, the factorization theorem for arbitrary unitaries and the analytic proofs lie outside this formalization.
\section{Relative error with finite random bits}\label{app:random}
We prove \thm{thm:fpras}. Write \(c=\sqrt{2\pi}/2\), \(H=c\,\E I_x(g)\), and \(L_0=\max_\sigma\norm{v_\sigma}\). By \eqref{eq:lovasz}, \(I_x\) is \(L_0\)-Lipschitz. Evenness gives \(I_x(g)\geq|\ip g{v_\sigma}|\) for every \(\sigma\), so
\begin{equation}\label{eq:slope}
 H\geq c\sqrt{2/\pi}\,L_0=L_0.
\end{equation}

\subsection{Detecting zero and controlling the variance}
Group coincident sites and return zero for a single site or when all site-versus-rest ranks are one. In the latter case the tensor is a product across the sites. Conversely if \(H=0\), \eqref{eq:slope} forces \(I_x\equiv0\). Choose a direction separating the distinct sites. All gaps in \eqref{eq:lovasz} for the grouped order are positive. Every prefix then has cut rank one. Split off the first site and continue inductively, so the state is a product. This deterministic test handles \(d=0\) as well.

Assume \(H>0\). For independent standard Gaussians \(G,G'\), let
\(G_\theta=G\cos\theta+G'\sin\theta\) for \(0\leq\theta\leq\pi/2\).
Then \(G_\theta,\dot G_\theta\) are independent standard Gaussian vectors. A maximum of finitely many linear functions is differentiable off the finitely many tie hyperplanes of distinct slopes. Along a sample path the function is absolutely continuous. For each fixed \(\theta\) the derivative almost surely equals \(\ip{v_{\sigma(G_\theta)}}{\dot G_\theta}\), with conditional squared expectation at most \(L_0^2\). Fubini and Cauchy--Schwarz yield
\[
 2\Var I_x(G)=\E(I_x(G)-I_x(G'))^2
 \leq \frac{\pi}{2}\int_0^{\pi/2}
  \E\left|\frac{\mathrm d}{\mathrm d\theta}I_x(G_\theta)\right|^2\dd\theta
 \leq\frac{\pi^2}{4}L_0^2.
\]
Therefore \(\Var(cI_x(G))\leq(\pi^3/16)H^2<2H^2\). Each sample needs sorting and at most \(|J|-1\) cut-rank queries.

Use \(B=\lceil128\eps^{-2}\rceil\) samples in each of \(k\) independent blocks, with \(k\) the least positive odd integer at least \(\log(2/\delta)\). By Chebyshev's inequality each block average has error above \(\eps H/2\) with probability at most \(1/16\). At least half the blocks fail with probability at most \(2^k(1/16)^{k/2}\leq\delta/2\). We take the median of the block averages.

\subsection{Coupling to a discrete Gaussian generator}
For each of the \(M_0=dBk\) needed coordinates take the Box--Muller variable~\cite{Box}
\[
 Z=\sqrt{-2\ln U}\cos(2\pi V)
\]
for independent uniform \(U,V\in(0,1)\). In polar coordinates \(r=\sqrt{-2\ln U}\) has density \(r\exp(-r^2/2)\) and the angle is uniform independently. Dividing by the polar Jacobian \(r\) gives the planar standard Gaussian density. Thus its first coordinate is standard normal. Use fresh uniforms for each coordinate.

Set
\[
 q_0=\lceil\log(2M_0/\delta)\rceil,\qquad
 p=q_0+2\lceil\log(64d/\eps)\rceil+2 .
\]
With probability at least \(1-\delta/2\) all \(U\)'s are at least \(2^{-q_0}\). Couple the ideal variables to the midpoints of the intervals specified by their first \(p\) binary digits. On this event the original and rounded radial uniforms are at least \(2^{-q_0-1}\). The derivative of \(\ln\), the inequality \(|\sqrt a-\sqrt b|\leq\sqrt{|a-b|}\), and the Lipschitz bound on cosine give an absolute error per coordinate at most
\begin{equation}\label{eq:boxerr}
 2^{(q_0+2-p)/2}+7\sqrt{2(q_0+1)}\,2^{-p}\leq\eps/(32d).
\end{equation}
Indeed the first term is at most \(\eps/(64d)\), and the second at most \(7(\eps/(64d))^2/4\), using \(\sqrt{2(q_0+1)}\leq2^{q_0}\). Compute the elementary functions within another \(\eps/(32\sqrt d)\) per coordinate. The resulting rational vector has Euclidean error at most \(\eps/16\). Equations~\eqref{eq:slope} and~\eqref{eq:boxerr} bound the absolute perturbation of every sample value by \(c L_0\eps/16\leq\eps H/8\). This Lipschitz argument allows even the sorted order to change.

Use exact rational comparisons to sort the new projections. For each positive \(c\log r_T(A)\) approximate it to relative error at most \(\eps/8\), returning zero exactly for rank one. All gaps and all weights in \eqref{eq:lovasz} are nonnegative. On an ideal good block the final error is consequently at most
\[
 \frac{\eps H}{2}+\frac{\eps H}{8}
 +\frac{\eps}{8}\left(1+\frac{5\eps}{8}\right)H
 \leq \frac{53}{64}\eps H .
\]
Combining the two failure events proves the probability guarantee for the median.

The midpoints use \(p\) unbiased bits each. Even on the exceptional event the radial input is positive and its negative logarithm is \(O(p)\). Range-reduce logarithms by powers of two to \(z\in[1,2]\), where
\[
 \ln z=2\sum_{j\geq0}\frac{1}{2j+1}\left(\frac{z-1}{z+1}\right)^{2j+1}.
\]
The ratio in parentheses is at most \(1/3\). Rational bisection suffices for square roots, with twice the requested precision in the radicand by the square-root inequality. Cosine uses its Taylor series on a bounded interval. One may compute \(\pi\) from \(4(\arctan(1/2)+\arctan(1/3))\) by convergent series. These operations require only polynomially many bits and steps at the specified precisions. Positive rank logarithms are at least one. This proves the bit bound without assuming an exact-real oracle.
\section*{Use of generative AI}
\phantomsection\addcontentsline{toc}{section}{Use of generative AI}
ZiBo Diao organized the automated investigation. OpenAI Codex developed the
mathematical arguments, wrote the verification programs and prepared the
manuscript. Gemini and Claude critiqued the mathematical draft. Codex
evaluated their comments and revised the arguments. The computational
checks cover the stated finite cases. The proofs and references await
independent human verification.\par
\phantomsection\addcontentsline{toc}{section}{References}

\end{document}